\documentclass[11pt,a4paper]{article}

\usepackage[margin=1in,marginparwidth=0.8in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathrsfs,mathtools}
\usepackage{booktabs,microtype}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{xcolor}
\definecolor{linkblue}{RGB}{20,70,150}
\usepackage[colorlinks=true,linkcolor=linkblue,citecolor=linkblue,urlcolor=linkblue]{hyperref}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem*{theoremA}{Theorem A}
\newtheorem*{theoremB}{Theorem B}
\newtheorem*{theoremC}{Theorem C}
\newtheorem*{theoremD}{Theorem D}
\newtheorem*{theoremE}{Theorem E}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\F}{\mathbb F}
\newcommand{\Fq}{\mathbb F_q}
\newcommand{\kb}{\bar k}
\newcommand{\Cinf}{\mathbb C_\infty}
\newcommand{\Ga}{\mathbb G_a}
\newcommand{\A}{\mathbb A}
\newcommand{\Lie}{\operatorname{Lie}}
\newcommand{\trdeg}{\operatorname{trdeg}}
\newcommand{\Frac}{\operatorname{Frac}}
\newcommand{\codim}{\operatorname{codim}}
\newcommand{\Span}{\operatorname{span}}
\newcommand{\Gr}{\operatorname{Gr}}
\newcommand{\Fr}{\operatorname{Fr}}
\newcommand{\Gn}{G^\natural}
\newcommand{\cL}{\mathcal L}
\newcommand{\cJ}{\mathcal J}

\newcommand{\cU}{\mathcal U}
\newcommand{\cV}{\mathcal V}
\newcommand{\cW}{\mathcal W}
\newcommand{\fm}{\mathfrak m}
\newcommand{\fp}{\mathfrak p}
\newcommand{\Y}{\mathcal Y}
\newcommand{\sC}{{}^*C}

\title{Uniform Ax-Schanuel and Weak Zilber-Pink for Drinfeld Modules}
\author{Aleksandar Todorov\\
\small Faculty of Science and Engineering, University of Groningen\\
\small Broerstraat 5, Groningen, 9712 CP, the Netherlands\\
\small \href{mailto:atodorov.rs@gmail.com}{atodorov.rs@gmail.com}}
\date{}

\begin{document}
\maketitle
\vspace{0.5em}

\begin{abstract}
Let $q$ be a prime power, let $\mathbb{F}_q$ be the finite field with $q$ elements and let $k=\mathbb{F}_q(\theta)$. We prove an analogue of the weak Zilber-Pink conjecture for products of Drinfeld $\mathbb{F}_q[T]$-modules of generic characteristic and arbitrary ranks defined over the algebraic closure of $k$. It follows from a uniform Ax-Schanuel theorem for the exponential map of such a product, which holds over every algebraically closed field containing $k$. We also prove Ax-Schanuel and Ax-Lindemann theorems for these products, and we show that every curve in such a product that is invariant under a nonconstant element of $\mathbb{F}_q[T]$ is a torsion translate of a one-dimensional sub-module. In place of the differential fields used in characteristic zero, the proofs use ultraproducts of fields with Hasse-Schmidt derivations. The only transcendence input is an Ax-Schanuel theorem for Drinfeld modules in formal families. The results of this paper are formally verified in the Lean~4 proof assistant.
\end{abstract}
\vspace{0.8em}

\vspace{1em}

\section{Introduction}\label{sec:intro}

Many problems in diophantine geometry concern unlikely intersections. If $V$ and $Y$ are subvarieties of an algebraic variety of dimension $n$, their intersection is expected to have dimension $\dim V+\dim Y-n$, and to be empty when this number is negative. For a semiabelian variety, the Zilber-Pink conjecture asserts that intersections with the special subvarieties, which are the translates of algebraic subgroups by torsion points, are rarely larger than expected. More precisely, it predicts that the intersections of a subvariety $V$ with the special subvarieties of codimension greater than $\dim V$ are not Zariski dense in $V$, unless $V$ is contained in a proper special subvariety \cite{zilber-2002-exponential-sums,bombieri-masser-zannier-2007-anomalous,habegger-pila-2016-atypical}.

The functional counterpart of the conjecture is better understood. In its geometric form, Ax's theorem \cite{ax-1971-schanuel} states that an algebraic subvariety of $\mathbb C^n\times(\mathbb C^\times)^n$ meets the graph of the exponential map in a component of unexpectedly large dimension only if the image of that component lies in a translate of a proper subtorus. For semiabelian varieties in characteristic zero, Zilber and Kirby deduced from Ax's theorem a uniform Schanuel property by compactness. From it they deduced the weak form of Zilber's conjecture on intersections with tori, called weak CIT, which states that for a family of subvarieties, the atypical components of their intersections with translates of subtori lie in translates of finitely many proper subtori \cite[Corollary~3]{zilber-2002-exponential-sums}, \cite[Theorems~4.3 and~4.6]{kirby-2009-exponential-differential-equations}.

In this paper we prove the analogue of weak CIT for products of Drinfeld modules (Theorem~B). As in characteristic zero, we deduce it from a uniform Ax-Schanuel theorem (Theorem~A), which in turn rests on an Ax-Schanuel theorem for these products (Theorem~C). We also show that the curves invariant under a nonconstant element of $\Fq[T]$ are torsion translates of one-dimensional sub-modules (Theorem~D), and that the analogue of weak CIT fails in special characteristic (Theorem~E).

\subsection{Setting}

Let $q$ be a power of a prime $p$, let $A=\Fq[T]$ and $k=\Fq(\theta)$, and let $\kb$ be the algebraic closure of $k$ in the completion $\Cinf$ of an algebraic closure of $\Fq((1/\theta))$. Let $\phi_1,\ldots,\phi_n$ be Drinfeld $A$-modules of generic characteristic with coefficients in $\kb$, of arbitrary ranks (Section~\ref{sec:prelim}). Their product $G$ is the additive group $\Ga^n$ with the action $\Phi_a=(\phi_{1,a},\ldots,\phi_{n,a})$ of $a\in A$, and its exponential is $e_G(x)=(e_{\phi_i}(x_i))_i$.

The endomorphism field of $\phi_i$ is a finite extension of $k$ whose inseparable degree $m_i$ is a power of $p$. Following \cite[Section~9]{todorov-2026-unified-schanuel}, each $\phi_i$ is related by an isogeny and a purely inseparable map to a normalized module with separable endomorphism field, and the normalized modules fall into isogeny classes $\lambda$ with representatives $\psi_\lambda$ and endomorphism fields $E_\lambda$ (Section~\ref{ssec:norm}). This gives a homomorphism of algebraic groups $\pi:G\to\Gn=\prod_i\psi_{\lambda(i)}$ with finite kernel, and an additive polynomial map $\nu(x)=(\beta_ix_i^{m_i})_i$ of the Lie algebra with constants $\beta_i\in\kb^\times$, such that $\pi\circ e_G=e_{\Gn}\circ\nu$. A subspace of $\Lie\Gn$ is \emph{$E$-rational} if it is cut out, class by class, by linear forms with coefficients in the fields $E_\lambda$.

A formal family over an algebraically closed field $C\supseteq\kb$ is a complete local domain $S$ over $C$, topologically generated by elements $x_1,\ldots,x_n$ of its maximal ideal. Its dimension $h$ is the Krull dimension of $S$ (Section~\ref{ssec:formal}). For such a family we write $L_x$ for the smallest $E$-rational subspace $L$ with $\nu(x)\in L\otimes\Frac S$.

\subsection{The main theorem}

We prove a uniform Ax-Schanuel theorem for $G$. It is the analogue of Kirby's uniform Schanuel property for semiabelian varieties in characteristic zero \cite[Theorem~4.3]{kirby-2009-exponential-differential-equations}.

\begin{theoremA}[Theorems~\ref{thm:UAS} and~\ref{thm:UASgeneral}]
Let $W\subseteq\A^n\times\A^n\times P$ be an algebraic family over $\kb$. There is a finite set $\cL_W$ of $E$-rational subspaces with the following property. Let $C\supseteq\kb$ be algebraically closed, $c\in P(C)$, $a,b\in C^n$, and let $(S,x)$ be a formal family over $C$ of dimension $h$ such that $(a+x,b+e_G(x))$ lies on the fibre $W_c$. Then there is $L\in\cL_W$ with $\nu(x)\in L\otimes\Frac S$ and
\[
 h+\dim L\leq\dim W_c .
\]
\end{theoremA}

For a single formal family the subspace $L=L_x$ satisfies the inequality, by the Ax-Schanuel theorem for $G$ (Theorem~C below). The content of Theorem~A is that one finite list serves the whole algebraic family and every field $C$. When $h+n>\dim W_c$, the subspaces $L$ that occur are proper, so the formal family is atypical and lies in the translate by $(a,b)$ of an algebraic subgroup $\nu^{-1}(L)\times H_L$ of $\Lie G\times G$, which we now describe.

\subsection{Special subgroups}

For an $E$-rational $L$, the image $e_{\Gn}(L)$ is a connected sub-module of $\Gn$. The \emph{special subgroup} $H_L$ is the identity component of its preimage under $\pi$ (Definition~\ref{def:special}). It is the image under $e_G$ of the algebraic subgroup $\nu^{-1}(L)$ of $\Lie G$. A \emph{weakly special subvariety} is a translate of a special subgroup. The special subgroups are exactly the connected algebraic subgroups whose preimage under $e_G$ is algebraic near $0$ (Proposition~\ref{prop:intrinsic}). Every connected algebraic subgroup stable under $\Phi_T$, a sub-$\Phi$-module, is special, but not conversely. Let $\chi$ be the Drinfeld module of rank $q$ with $e_\chi(x)^q=e_C(x^q)$, where $C$ is the Carlitz module. Then $e_G$ maps the algebraic curve $y=x^q$ onto the special subgroup $v=u^q$ of $\chi\times C$, which is not a sub-module. This is the example of Binyamini, Novikov and Saettone \cite[Example~3.5]{bns-2026-pila-zannier-drinfeld}, which shows that an Ax-Lindemann theorem with sub-modules alone fails for modules of unequal ranks.

\subsection{Consequences}

The first consequence is weak Zilber-Pink for $G$. Let $V\subseteq G$ be irreducible, $J$ a special subgroup and $\gamma$ a point. A component $X$ of $V\cap(\gamma+J)$ is \emph{atypical} if its atypicality $t(X)=\dim X-(\dim V+\dim J-n)$ is positive. For an irreducible $W\subseteq G$ let $J_W$ be the smallest special subgroup with $W\subseteq w+J_W$ for $w\in W$, the special closure of $W$. Following Habegger, Pila, Daw and Ren, $W\subseteq V$ is \emph{weakly optimal} in $V$ if every irreducible $W'$ with $W\subsetneq W'\subseteq V$ has $\dim J_{W'}-\dim W'>\dim J_W-\dim W$.

\begin{theoremB}[Theorems~\ref{thm:weakCIT} and~\ref{thm:optimal}]
Let $(U_p)_{p\in P}$ be an algebraic family of irreducible subvarieties of $G$.
\begin{enumerate}
\item[(a)] There is a finite set $\cJ$ of proper special subgroups with the following property. Let $C\supseteq\kb$ be algebraically closed, $p\in P(C)$, $J$ a special subgroup, $\gamma\in G(C)$ and $X$ an atypical component of $U_p\cap(\gamma+J)$. Then there is $H\in\cJ$ with $X\subseteq x_0+H$ for $x_0\in X$ and $\codim H\geq t(X)$, and $X$ is a typical component of the intersection of $U_p\cap(x_0+H)$ with $(\gamma+J)\cap(x_0+H)$ inside $x_0+H$.
\item[(b)] There is a finite set $\Sigma$ of special subgroups such that $J_W\in\Sigma$ for every algebraically closed $C\supseteq\kb$, every $p\in P(C)$ and every $W$ weakly optimal in $U_p$.
\end{enumerate}
\end{theoremB}

Part (a) is the analogue of weak CIT in the form of Zilber and Kirby \cite[Corollary~3]{zilber-2002-exponential-sums}, as stated in \cite[Section~1.1]{kowalski-2026-green-fields}, and \cite[Theorem~4.6]{kirby-2009-exponential-differential-equations}, with special subgroups in place of algebraic subgroups. Part (b) is the analogue of the finiteness statement of Daw and Ren \cite[Proposition~6.3]{daw-ren-2018-hyperbolic-ax-schanuel}. In the setting of Shimura varieties this finiteness follows from Ax-Schanuel theorems by o-minimal definability \cite{pila-tsimerman-2016-ax-schanuel-j}, \cite[Proposition~6.3]{daw-ren-2018-hyperbolic-ax-schanuel}. Aslanyan and Pila-Scanlon proved weak Zilber-Pink statements from Ax-Schanuel and algebra alone \cite{aslanyan-2021-weak-mzpd,pila-scanlon-2021-effective-zp}. Part (b) implies that the union of the anomalous subvarieties of a variety is Zariski closed (Corollary~\ref{cor:anomalous}). Theorem~B is deduced from Theorem~A.

For Drinfeld modules, Brownawell and Masser proved unlikely intersection theorems for curves in additive groups with Frobenius structure and in products of three Carlitz modules, and conjectured the general case \cite{brownawell-masser-2017-additive,brownawell-masser-2022-carlitz}. Binyamini, Novikov and Saettone carried out the Pila-Zannier strategy for products of two Drinfeld modules of equal rank \cite{bns-2026-pila-zannier-drinfeld}, using the rigid analytic counting theorem of Binyamini and Kato \cite{binyamini-kato-2025-rigid-pila-wilkie}.

The non-uniform input is the Ax-Schanuel theorem for $G$, which we deduce from \cite[Theorem~1]{todorov-2026-unified-schanuel}.

\begin{theoremC}[Theorems~\ref{thm:formalAS} and~\ref{thm:AL}, Proposition~\ref{prop:submodules}]
Let $(S,x)$ be a formal family of dimension $h$ over $C$. Then
\[
 \trdeg_CC\bigl(x,e_G(x)\bigr)\geq h+\dim L_x .
\]
If $V\subseteq G$ is algebraic over $\Cinf$ and $Z$ is a maximal irreducible algebraic subvariety of $\Lie G$ with $e_G(Z)\subseteq V$, then $e_G(Z)$ is weakly special. The special subgroups coincide with the sub-$\Phi$-modules if and only if any two factors with isogenous normalizations are isogenous.
\end{theoremC}

An Ax-Schanuel theorem of this kind was proved by Todorov, for the Carlitz exponentials of several ranks \cite{todorov-2026-carlitz-ax-schanuel} and for arbitrary Drinfeld modules with algebraic coefficients in formal families over every algebraically closed field \cite[Theorem~1]{todorov-2026-unified-schanuel}. For the Carlitz exponential in rank one, an Ax-Schanuel theorem was obtained independently and concurrently by Baker \cite[Theorem~3.1]{baker-2026-carlitz-quasiminimality}. Kowalski notes that \cite{todorov-2026-unified-schanuel} answers his question on a formal Ax-Schanuel theorem for Drinfeld exponentials with algebraic coefficients \cite[Section~6.2.2]{kowalski-2026-green-fields}.

Theorem~C extends the Ax-Lindemann theorem of Binyamini, Novikov and Saettone \cite[Theorem~3.1]{bns-2026-pila-zannier-drinfeld} from two factors of equal rank to any number of factors of any ranks, and from Ax-Lindemann to Ax-Schanuel, for modules with algebraic coefficients (Remark~\ref{rem:BNS}). They name an Ax-Schanuel theorem for the Drinfeld exponential as the next step towards higher unlikely intersections \cite[p.~6]{binyamini-novikov-saettone-2026-ax-schanuel-j}.

Theorem~B for $G\times G$ implies that every irreducible curve in a product of two Drinfeld modules invariant under some $\Phi_a$ with $a\notin\Fq$ is weakly special (Proposition~\ref{prop:necessary}). This is the analogue of the theorem that subvarieties of abelian varieties invariant under multiplication by an integer are torsion cosets. We prove it directly, without Ax-Schanuel and with a sharper conclusion.

\begin{theoremD}[Theorem~\ref{thm:invariant}]
Let $a\in A\setminus\Fq$ and let $V\subset G$ be an irreducible curve over an algebraically closed field $K\supseteq\kb$ with $\Phi_a(V)\subseteq V$. Then $V=x_0+B$, where $\Phi_a(x_0)=x_0$ and $B$ is a one-dimensional sub-$\Phi$-module. In particular $V$ is a torsion translate of a special subgroup, and it is defined over $\kb$.
\end{theoremD}

For Drinfeld modules, the analogues of the Manin-Mumford and Mordell-Lang conjectures were proposed by Denis and proved for powers of one module by Scanlon \cite{scanlon-2002-torsion-drinfeld} and Ghioca \cite{ghioca-2005-mordell-lang-drinfeld}. Breuer and Hubschmid proved the Andr\'e-Oort conjecture for Drinfeld modular varieties \cite{breuer-2005-andre-oort,hubschmid-2013-andre-oort}.

Both the restriction to special subgroups and the hypothesis of generic characteristic are necessary. Weak CIT fails for the fourth power of the Carlitz module if all algebraic subgroups of $\Ga^4$ are admitted (Proposition~\ref{prop:allsubgroups}). In special characteristic it fails even for sub-modules.

\begin{theoremE}[Proposition~\ref{prop:specialchar}]
Let $\psi$ be the Drinfeld module of special characteristic with $\psi_T(Z)=Z^q$. Then the conclusion of Theorem~B(a) fails for $\psi^4$, with special subgroups the connected sub-modules, already for the surface $V\times V$, where $V$ is the hyperbola $xy=1$.
\end{theoremE}

The same failure occurs for tori in positive characteristic. Take the curve $X=\{x+y=1\}$ in $\mathbb G_m^2$ over a field of characteristic $p$ and the surface $X\times X$ in $\mathbb G_m^4$. For every power $Q$ of $p$ the graph of the $Q$-th power map meets $X\times X$ in a curve, although the expected dimension is zero, and no finite list of proper subtori accounts for all these curves. This example of Bays and Zilber is recalled by Kowalski \cite[Section~1.3]{kowalski-2026-green-fields}, who replaces weak CIT by an ultraproduct estimate, and Bays proposed a corrected conjecture with Frobenius exponents \cite{bays-2007-citp}. In both cases the reason is that Frobenius is an endomorphism, so there are infinitely many subgroups that are graphs of inseparable isogenies. In generic characteristic every morphism of Drinfeld modules is separable, and no graph of an inseparable isogeny is special (Proposition~\ref{prop:sepisog}). In special characteristic, Baker exhibited counterexamples to the full Zilber-Pink conjecture \cite[Theorem~3]{baker-2026-unlikely-intersections-drinfeld}.

\subsection{The method}

Kirby proves the uniform Schanuel property by compactness in differential fields, where the rank of a Jacobian matrix is expressed by first-order formulas. In characteristic $p$ derivations kill $p$-th powers, and coefficientwise ultraproducts of formal germs can acquire linear relations that none of the germs satisfy (Section~\ref{ssec:gap}). We replace formal germs by fields with a Hasse-Schmidt structure, that is, a ring homomorphism $D:K\to K[[t_1,\ldots,t_h]]$ that is the identity modulo $(t)$. The exponential satisfies $D(e_\phi(z))=e_\phi(z)+e_\phi(D(z)-z)$ for every such structure, because the tails of an additive series with coefficients in a perfect field are high $p$-th powers (Lemma~\ref{lem:HSE}). Each coefficient of this equation is an identity with finitely many terms, so it survives exact ultraproducts. A Hasse-Schmidt form of Theorem~C holds with relations counted modulo the constant field (Theorem~\ref{thm:HSAS}). In an ultraproduct the constant field is large, and relations that become infinitely inseparable are turned into honest relations one Frobenius scale at a time (Proposition~\ref{prop:multiscale}). Theorem~B follows from Theorem~A by an induction over special subgroups, in which the parametric family of Lie-side subgroups $\nu^{-1}(L)$ replaces the family of linear subspaces used by Kirby.

\subsection{Organization}

The only transcendence input is \cite[Theorem~1]{todorov-2026-unified-schanuel} in its setting (F), recalled as Theorem~\ref{thm:main}, together with the normalization of \cite[Section~9]{todorov-2026-unified-schanuel}.

Section~\ref{sec:prelim} fixes notation and recalls the normalization. Section~\ref{sec:special} studies special subgroups. Section~\ref{sec:AS} proves Theorem~C, Section~\ref{sec:uniform} proves Theorem~A and Section~\ref{sec:WZP} proves Theorem~B. Section~\ref{sec:examples} contains examples and counterexamples, including Theorems~D and~E, Section~\ref{sec:further} discusses further directions and Section~\ref{sec:formal} describes the formalization.

\paragraph{Formal verification.} Theorems~A to~E and the other results listed in Table~\ref{tab:lean} have been formally verified in the Lean~4 proof assistant \cite{demoura2021lean4} using the Mathlib library \cite{mathlib2020}. Pink's open image theorem and the Tate conjecture for Drinfeld modules, which enter through Theorem~\ref{thm:main}, appear in the formal statements as hypotheses. The Lean source is available on \href{https://github.com/atodorov284/drinfeld-weak-zilber-pink}{GitHub} \cite{drinfeldweakzilberpink}, and the formalization is described in Section~\ref{sec:formal}. The formalization has been independently verified and registered in the Palomar registry \cite{palomar2026weakzilberpink}.

\section{Preliminaries}\label{sec:prelim}

\subsection{Drinfeld modules}

A Drinfeld $A$-module of rank $r\geq1$ with coefficients in $\kb$ is given by an additive polynomial
\[
 \phi_T(Z)=\theta Z+\sum_{j=1}^r\kappa_jZ^{q^j},\qquad\kappa_j\in\kb,\ \kappa_r\neq0 .
\]
Since $T$ acts on the tangent space by the transcendental element $\theta$, such a module has \emph{generic characteristic}. A Carlitz module $C^{(r)}$ over $\F_{q^r}[T]$, with $C^{(r)}_T(Z)=\theta Z+Z^{q^r}$, is regarded over $A$ by restriction of scalars, which keeps $C^{(r)}_T$ and its exponential and gives a module of rank $r$. The exponential $e_\phi(Z)=\sum_{j\geq0}c_jZ^{q^j}$, with $c_0=1$ and $c_j\in\kb$, is the unique such series with $e_\phi(\theta Z)=\phi_T(e_\phi(Z))$. It is an entire $\Fq$-linear surjection $\Cinf\to\Cinf$ whose kernel $\Lambda_\phi$ is a discrete $A$-submodule of rank $r$, the period lattice \cite[Chapter~4]{goss-1996-basic-structures}. The formal inverse of $e_\phi$ is the logarithm $\log_\phi(Z)=Z+\cdots$. It has coefficients in $\kb$ and satisfies $\log_\phi(\phi_a(Z))=a(\theta)\log_\phi(Z)$ for $a\in A$.

A morphism $\phi\to\psi$ over a field $K\supseteq k$ is an additive polynomial $P$ over $K$ with $P\circ\phi_T=\psi_T\circ P$. A nonzero morphism is an isogeny, and its linear coefficient $dP$ is its differential. The differentials of endomorphisms of $\phi$ form an order $R_\phi$ in a finite extension $E_\phi$ of $k$, the endomorphism field \cite[Section~9]{todorov-2026-unified-schanuel}.

\begin{lemma}\label{lem:separable}
Let $K\supseteq k$ be a field and let $P$ be a nonzero morphism $\phi\to\psi$ of Drinfeld modules over $K$. Then $dP\neq0$, so $P$ is separable, and $P(e_\phi(u))=e_\psi((dP)u)$. If $K$ is algebraically closed and $\phi,\psi$ have coefficients in $\kb$, then $P$ has coefficients in $\kb$.
\end{lemma}

\begin{proof}
Write $P=\sum_{i\geq i_0}b_iZ^{q^i}$ with $b_{i_0}\neq0$. The lowest terms of $P\circ\phi_T=\psi_T\circ P$ give $b_{i_0}\theta^{q^{i_0}}=\theta b_{i_0}$, so $i_0=0$ because $\theta$ is transcendental over $\Fq$. The identity with exponentials follows from uniqueness of the exponential series. The last assertion is proved in \cite[Section~9]{todorov-2026-unified-schanuel}. The kernel of $P$ is finite and stable under $\phi_T$, so it consists of torsion points, which are algebraic, and comparison of leading terms makes the leading coefficient algebraic.
\end{proof}

So no Frobenius map and no new endomorphism appears over any extension of $\kb$.

\subsection{Products}

We fix Drinfeld modules $\phi_1,\ldots,\phi_n$ with coefficients in $\kb$, of ranks $r_1,\ldots,r_n$, with repetitions allowed. Let $G=\phi_1\times\cdots\times\phi_n$. As an algebraic group over $\kb$ it is $\Ga^n$ with the action $\Phi_a=(\phi_{1,a},\ldots,\phi_{n,a})$ of $a\in A$. Its base change to an algebraically closed field $C\supseteq\kb$ is again denoted $G$. We identify $\Lie G$ with $\Ga^n$, on which $a$ acts by the scalar $a(\theta)$, and write
\[
 e_G(x)=(e_{\phi_i}(x_i))_i,\qquad\log_G(y)=(\log_{\phi_i}(y_i))_i,\qquad\Lambda_G=\prod_i\Lambda_{\phi_i}.
\]
A \emph{sub-$\Phi$-module} of $G$ is a connected algebraic subgroup stable under $\Phi_T$, equivalently under every $\Phi_a$.

\subsection{The normalization}\label{ssec:norm}

We recall the normalization of \cite[Section~9]{todorov-2026-unified-schanuel}. Let $E_i=E_{\phi_i}$ and let $m_i$ be the inseparable degree of $E_i$ over $k$.
\begin{enumerate}
\item There is an isogeny $P_i:\phi_i\to\phi_i^*$ with $dP_i=1$ onto the module with lattice $\mathcal O_{E_i}\Lambda_{\phi_i}$, where $\mathcal O_{E_i}$ is the integral closure of $A$ in $E_i$. It is defined over $\kb$.
\item The module $\phi_i^*$ has an endomorphism $D_i$ with differential $\theta^{1/m_i}$ and $D_i^{\circ m_i}=\phi^*_{i,T}$. Raising the coefficients of $D_i$ to the power $m_i$ gives a Drinfeld module $\phi_i^\natural$, the \emph{normalization} of $\phi_i$. It has rank $r_i/m_i$ and separable endomorphism field $E_i^{m_i}$, and
\begin{equation}\label{eq:midentity}
 e_{\phi_i^\natural}(u^{m_i})=e_{\phi_i^*}(u)^{m_i},\qquad\Lambda_{\phi_i^\natural}=\Lambda_{\phi_i^*}^{m_i},
\end{equation}
by \cite[identity~(12)]{todorov-2026-unified-schanuel}, where $\Lambda^{m}$ denotes the set of $m$-th powers.
\item We group the normalized modules into isogeny classes. For a class $\lambda$ let $I_\lambda$ be the set of indices $i$ with $\phi_i^\natural$ in $\lambda$. We choose a representative $\psi_\lambda$, with endomorphism field $E_\lambda$, which is separable over $k$, endomorphism order $R_\lambda$ and rank $n_\lambda$. For $i\in I_\lambda$ we choose an isogeny $Q_i:\phi_i^\natural\to\psi_\lambda$ and write $\beta_i=dQ_i$. Then $r_i=m_in_\lambda$.
\end{enumerate}
We write $\lambda(i)$ for the class of $i$ and $\Gn=\prod_{i=1}^n\psi_{\lambda(i)}$, with exponential $e_{\Gn}$ and lattice $\Lambda_{\Gn}$.

\begin{definition}\label{def:pinu}
Define $\pi:G\to\Gn$ and $\nu:\Lie G\to\Lie\Gn$ by
\[
 \pi_i(y)=Q_i\bigl(P_i(y_i)^{m_i}\bigr),\qquad\nu(x)_i=\beta_ix_i^{m_i}.
\]
\end{definition}

\begin{lemma}\label{lem:pinu}
\begin{enumerate}
\item[(a)] $\pi$ is a surjective homomorphism of algebraic groups over $\kb$ with finite kernel, of inseparable degree $\prod_im_i$.
\item[(b)] $\pi\circ e_G=e_{\Gn}\circ\nu$, as entire functions and as formal power series with coefficients in $\kb$. Hence $\nu\circ\log_G=\log_{\Gn}\circ\pi$ as formal power series.
\item[(c)] $\nu$ is a homomorphism of algebraic groups, bijective on points over every perfect field, and a universal homeomorphism. Moreover $\nu(\Lambda_G)\subseteq\Lambda_{\Gn}$.
\item[(d)] $\pi_i\circ\phi_{i,T}=\psi_{\lambda(i),T^{m_i}}\circ\pi_i$. In particular $\pi$ is not $A$-linear unless all $m_i$ equal $1$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Each $\pi_i$ is a nonzero additive polynomial in one variable. $P_i$ and $Q_i$ are separable by Lemma~\ref{lem:separable}, and $y\mapsto y^{m_i}$ is purely inseparable of degree $m_i$. (b) By \eqref{eq:midentity}, $Q_i(P_i(e_{\phi_i}(\xi))^{m_i})=Q_i(e_{\phi_i^*}(\xi)^{m_i})=Q_i(e_{\phi_i^\natural}(\xi^{m_i}))=e_{\psi_{\lambda(i)}}(\beta_i\xi^{m_i})$. An identity of entire functions with coefficients in $\kb$ is an identity of formal power series. Composing with $\log_G$ on the right and with $\log_{\Gn}$ on the left gives the second identity. (c) Each coordinate of $\nu$ is a nonzero constant times a power of Frobenius. We have $\Lambda_{\phi_i}\subseteq\Lambda_{\phi_i^*}$, $\Lambda_{\phi_i^*}^{m_i}=\Lambda_{\phi_i^\natural}$ by \eqref{eq:midentity}, and $\beta_i\Lambda_{\phi_i^\natural}\subseteq\Lambda_{\psi_{\lambda(i)}}$. (d) We have $(D_i^{\circ m_i}(y))^{m_i}=(D_i^{(m_i)})^{\circ m_i}(y^{m_i})=\phi^\natural_{i,T^{m_i}}(y^{m_i})$, where $D^{(m)}$ has the coefficients of $D$ raised to the power $m$, and $Q_i$ is $A$-linear.
\end{proof}

\subsection{Varieties, formal families and parametric families}\label{ssec:formal}

A variety over a field is a reduced separated scheme of finite type, and subvarieties are closed. Let $C\supseteq\kb$ be algebraically closed. Following \cite[Section~1.2]{todorov-2026-unified-schanuel}, a \emph{formal family} over $C$ is a complete local domain $S=C[[X_1,\ldots,X_n]]/\fp$, with $\fp$ prime, together with the images $x_1,\ldots,x_n$ of the variables, which lie in the maximal ideal $\fm_S$. Its dimension is $h=\dim S$. The series $e_{\phi_i}(x_i)$ converge in $S$. A formal family $(S,x)$ \emph{lies on} a subvariety $W\subseteq\A^n\times\A^n$ over $C$ if $f(x,e_G(x))=0$ in $S$ for every $f$ in the ideal of $W$. Since $\trdeg_CC(x,e_G(x))$ is the dimension of the locus over $C$ of the point $(x,e_G(x))$ of $W$,
\begin{equation}\label{eq:trdegdim}
 \trdeg_CC(x,e_G(x))\leq\dim W\quad\text{if }(S,x)\text{ lies on }W .
\end{equation}

For a Drinfeld module $\phi$ of rank $r$ and an argument $x$, the \emph{observation of length one} is the tuple $\Y_{\phi,1}(x)=(x,e_\phi(x),\gamma_{\phi,1,0}(x),\ldots,\gamma_{\phi,r,0}(x))$ of \cite[Section~1.1]{todorov-2026-unified-schanuel}, which consists of $x$, its exponential and its quasi-logarithms. They satisfy $\sum_{j=1}^r\kappa_j\gamma_{\phi,j,0}(x)=e_\phi(x)-x$ with $\kappa_r\neq0$. The transcendence input of this paper is the following special case of a theorem of Todorov, with all lengths equal to one and in setting~(F).

\begin{theorem}[{\cite[Theorem~1(a), setting (F)]{todorov-2026-unified-schanuel}}]\label{thm:main}
Let $(S,x)$ be a formal family of dimension $h$ over an algebraically closed field $C\supseteq\kb$. Put $u_i=\beta_ix_i^{m_i}$, and for a class $\lambda$ and $j\geq1$ let $d_{\lambda j}$ be the dimension over $E_\lambda$ of the span of the $u_i$ with $i\in I_\lambda$ and $m_i\geq j$. Then
\[
 \trdeg_CC\bigl(\Y_{\phi_i,1}(x_i):1\leq i\leq n\bigr)\geq h+\sum_\lambda n_\lambda\sum_{j\geq1}d_{\lambda j}.
\]
\end{theorem}

The proof of setting (F) in \cite[Section~8]{todorov-2026-unified-schanuel} replaces $C$ by the finitely generated field of coefficients of the locus, so it places no restriction on the cardinality of $C$. This matters in Section~\ref{sec:uniform}, where $C$ is the algebraic closure of an ultraproduct.

A \emph{parametric family} of subvarieties of a variety $X$ over $\kb$ is a variety $P$ over $\kb$ together with a closed subset $U\subseteq X\times P$. Its fibres are the closed subsets $U_c\subseteq X_C$ for $c\in P(C)$. Dimension of fibres is constructible and invariant under extension of algebraically closed fields \cite[Tags~05F9 and~05F8]{stacks-project}, \cite[Proposition~9.2.6.1]{grothendieck-1966-ega-iv-3}. After a stratification of $P$, the irreducible components of the fibres of a parametric family are the fibres of finitely many parametric families with irreducible fibres \cite[9.7.7]{grothendieck-1966-ega-iv-3}, and translates of fibres by points of the parameter space again form parametric families.

\section{Special subgroups}\label{sec:special}

\subsection{Definition}

\begin{definition}\label{def:rational}
Let $C\supseteq\kb$ be algebraically closed and write $\Lie\Gn_C=\bigoplus_\lambda C^{I_\lambda}$. A subspace $L$ is \emph{$E$-rational} if $L=\bigoplus_\lambda L_\lambda$, where each $L_\lambda\subseteq C^{I_\lambda}$ is cut out by linear forms with coefficients in $E_\lambda$. For an $E$-rational $L$ put $S_L=\nu^{-1}(L)\subseteq\Lie G$.
\end{definition}

An $E$-rational subspace is defined over $\kb$, so $E$-rational subspaces over different fields correspond by base change. For a tuple $x$ in a field $F\supseteq C$ we write $L_x$ for the smallest $E$-rational $L$ with $\nu(x)\in L\otimes_CF$. Its annihilator in $\bigoplus_\lambda E_\lambda^{I_\lambda}$ is the space of $E_\lambda$-linear relations among the $\nu(x)_i$, so
\begin{equation}\label{eq:dimLx}
 \dim L_x=\sum_\lambda\dim_{E_\lambda}\Span_{E_\lambda}\{\beta_ix_i^{m_i}:i\in I_\lambda\}.
\end{equation}

Let $L$ be $E$-rational. Choose an $E_\lambda$-basis of each $L_\lambda$ and scale it into $R_\lambda^{I_\lambda}$. A basis vector $w$ gives the homomorphism $\psi_\lambda\to\psi_\lambda^{I_\lambda}$, $y\mapsto([w_i](y))_i$, where $[w_i]$ is the endomorphism with differential $w_i$, and $([w_i](e_{\psi_\lambda}(z)))_i=e_{\psi_\lambda^{I_\lambda}}(wz)$. Together these homomorphisms give a homomorphism to $\Gn$ over $\kb$ whose image is $e_{\Gn}(L)$, by surjectivity of the exponentials. So
\[
 H'_L:=e_{\Gn}(L)
\]
is a connected algebraic subgroup of $\Gn$ defined over $\kb$, and it is a sub-module. By Thiery's theorem, as quoted by Demangos \cite[Theorem~8]{demangos-2016-manin-mumford-t-modules}, every connected sub-module of $\Gn$ arises in this way \cite{thiery-1995-lindemann}. We do not use this.

\begin{definition}\label{def:special}
For an $E$-rational $L$ let $H_L$ be the identity component of the reduced preimage $\pi^{-1}(H'_L)_{\mathrm{red}}$. A \emph{special subgroup} of $G$ is a subgroup of the form $H_L$. A \emph{weakly special subvariety} of $G_C$ is a translate $\gamma+H$ of a special subgroup $H$ by an arbitrary $\gamma\in G(C)$.
\end{definition}

Every special subgroup is defined over $\kb$, and $H_L$ over $C$ means the base change of its $\kb$-form. Its ideal is generated over $\kb$, because $\kb$ is perfect. There are countably many special subgroups. By Proposition~\ref{prop:intrinsic} below, the class of special subgroups does not depend on the choices made in Section~\ref{ssec:norm}.

\subsection{Basic properties}

Let $M=\max_im_i$. For $b\in A\setminus\{0\}$ let $\Theta_b=\operatorname{diag}(b(\theta)^{M/m_i})$, and for $\varepsilon>0$ let $B_\varepsilon\subseteq\Cinf^n$ be the ball of radius $\varepsilon$ about $0$.

\begin{lemma}\label{lem:structure}
Let $L$ be $E$-rational of dimension $d$.
\begin{enumerate}
\item[(a)] $S_L$ is an irreducible algebraic subgroup of $\Lie G$ of dimension $d$, and $\Theta_bS_L=S_L$ for $b\in A\setminus\{0\}$.
\item[(b)] Over $\Cinf$ we have $e_G(S_L)=H_L(\Cinf)$, and $\dim H_L=\dim H'_L=d$.
\item[(c)] $e_G^{-1}(H_L)=S_L+\Lambda_G$, and there is $\varepsilon>0$ with $e_G^{-1}(H_L)\cap B_\varepsilon=S_L\cap B_\varepsilon$.
\item[(d)] $L\mapsto H_L$ is an inclusion preserving bijection from the $E$-rational subspaces onto the special subgroups. Moreover $(H_{L_1}\cap H_{L_2})^0=H_{L_1\cap L_2}$ and $H_{L_1}+H_{L_2}=H_{L_1+L_2}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By Lemma~\ref{lem:pinu}(c), $S_L=\nu^{-1}(L)$ is closed and irreducible of dimension $d$, and it is a subgroup because $\nu$ is additive. Since $\nu(\Theta_bx)=b(\theta)^M\nu(x)$ and $L$ is a linear subspace, $\Theta_b^{\pm1}S_L\subseteq S_L$.

We next prove that $e_G(S_L)$ is a connected algebraic subgroup. Choose $a\in A\setminus\{0\}$ such that for every $i$ there are isogenies $R_i:\psi_{\lambda(i)}\to\phi_i^\natural$ with $R_i\circ Q_i=\phi^\natural_{i,a}$ and $R'_i:\phi_i^*\to\phi_i$ with $dR'_i=a(\theta)$. Such a common $a$ exists, because reverse isogenies exist with differentials in $A$ \cite[Section~9]{todorov-2026-unified-schanuel}, and we may compose them with $\phi^\natural_{i,c}$ and $\phi^*_{i,c}$ for suitable $c\in A$. Let $L^\natural=\operatorname{diag}(\beta_i)^{-1}L$, a subspace with $a(\theta)L^\natural=L^\natural$, and let $\Psi^\natural=\prod_i\phi_i^\natural$. Since $dR_i=a(\theta)/\beta_i$, the homomorphism $R=(R_i)$ maps $H'_L=e_{\Gn}(L)$ onto $e_{\Psi^\natural}(a(\theta)L^\natural)=e_{\Psi^\natural}(L^\natural)$, which is therefore a connected algebraic subgroup $H^\natural$. Let $G^*=\prod_i\phi_i^*$ and $\Fr(y)=(y_i^{m_i})_i$. By \eqref{eq:midentity}, $\Fr(e_{G^*}(x))=e_{\Psi^\natural}((x_i^{m_i})_i)$, and $x\mapsto(x_i^{m_i})_i$ maps $S_L$ bijectively onto $L^\natural$. Hence $\Fr(e_{G^*}(S_L))=H^\natural$. Since $\Fr$ is bijective on points and a homeomorphism for the Zariski topology, $e_{G^*}(S_L)=\Fr^{-1}(H^\natural)$ is a closed irreducible subgroup. Finally let $R''=(R'_i\circ\phi^*_{i,a^{M/m_i-1}})_i$, whose differential is $\Theta_a$. Then $e_G(\Theta_ax)=R''(e_{G^*}(x))$, because $e_{G^*}=P\circ e_G$ with $P=(P_i)$ of differential one, and by (a), $e_G(S_L)=e_G(\Theta_aS_L)=R''(e_{G^*}(S_L))$ is a connected algebraic subgroup.

(c) If $e_G(x)=e_G(s)$ with $s\in S_L$, then $x-s\in\Lambda_G$, so $e_G^{-1}(e_G(S_L))=S_L+\Lambda_G$. Choose a matrix $N$ with rows in $\bigoplus_\lambda R_\lambda^{I_\lambda}$ and kernel $L$, and put $\pi_L=N\circ\nu$. This is an additive polynomial map with $\pi_L^{-1}(0)=S_L$ as sets. By Lemma~\ref{lem:pinu}(c), $\pi_L(\Lambda_G)\subseteq N(\Lambda_{\Gn})$, and $N$ maps $\Lambda_{\Gn}$ into a product of lattices, because $R_\lambda$ preserves $\Lambda_{\psi_\lambda}$. So $\pi_L(\Lambda_G)$ is discrete. If $x=s+\ell$ is small with $s\in S_L$ and $\ell\in\Lambda_G$, then $\pi_L(x)=\pi_L(\ell)$ is small and lies in a discrete set, so it vanishes and $x\in S_L$. These two facts give (c) for $e_G(S_L)$ in place of $H_L$, and (b) then gives (c).

(b) By Lemma~\ref{lem:pinu}(b) and the surjectivity of $\nu$ on $\Cinf$-points, $\pi(e_G(S_L))=e_{\Gn}(\nu(S_L))=H'_L$. So $e_G(S_L)$ is a connected subgroup of $\pi^{-1}(H'_L)$, hence contained in $H_L$. On a small ball $e_G$ is an isometry, so by the proof of (c) the analytic germ of $e_G(S_L)$ at $0$ is $e_G(S_L\cap B_\varepsilon)$, of dimension $d$, and $\dim e_G(S_L)=d$. The same argument for $\Gn$ in place of $G$ gives $\dim H'_L=d$, and $\dim H_L=\dim H'_L$ because $\pi$ is finite. Two connected algebraic groups of the same dimension, one inside the other, coincide.

(d) By (c) the germs at $0$ of $H_L$ and of $S_L$ correspond under $e_G$. Two connected algebraic subgroups with the same germ at $0$ coincide, and $S_{L_1}\subseteq S_{L_2}$ if and only if $L_1\subseteq L_2$. This gives injectivity and monotonicity. Since $S_{L_1}\cap S_{L_2}=S_{L_1\cap L_2}$ and the components of $H_{L_1}\cap H_{L_2}$ other than the identity component avoid a neighbourhood of $0$, the germ of $(H_{L_1}\cap H_{L_2})^0$ is that of $H_{L_1\cap L_2}$. Sums follow from additivity of $\nu$ and $e_G$.
\end{proof}

\subsection{The formal criterion}

For a variety $Y$ over $C$ and $y_0\in Y(C)$ we write $\widehat Y_{y_0}$ for the formal germ, the spectrum of the completed local ring. Since $e_G$, $\log_G$, $e_{\Gn}$ and $\log_{\Gn}$ have coefficients in $\kb$, they act on formal points at the origin over every $C$.

\begin{lemma}[formal criterion]\label{lem:formal}
Let $C\supseteq\kb$ be algebraically closed, let $S$ be a complete local domain over $C$, let $z\in\fm_S^n$ and $x=\log_G(z)$. Let $L$ be $E$-rational. Then $f(z)=0$ for every $f$ in the ideal of $H_L$ if and only if $\nu(x)\in L\otimes_C\Frac S$.
\end{lemma}

\begin{proof}
Let $d=\dim L$ and choose a matrix $M'$ over $E\subseteq\kb$ whose columns form a basis of $L$. A polynomial vanishing on $H'_L$ vanishes on $e_{\Gn}(M'v)$ for all $v\in\Cinf^d$. This is an identity of power series in $v$ with coefficients in $\kb$, so it remains valid for formal $v$ over $C$. Hence $e_{\Gn}(\widehat L_0)\subseteq\widehat{(H'_L)}_0$. Both are smooth irreducible formal germs of dimension $d$, because $e_{\Gn}$ is a formal automorphism and $H'_L$ is a smooth group of dimension $d$ by Lemma~\ref{lem:structure}(b). So they are equal.

Since $S$ is a domain, a formal point with values in $S$ lies on $\pi^{-1}(H'_L)$ if and only if it lies on the reduced subscheme, and since it is a point at $0$, if and only if it lies on the identity component $H_L$. So $z$ lies on $H_L$ if and only if $\pi(z)$ lies on $H'_L$. By Lemma~\ref{lem:pinu}(b), $\log_{\Gn}(\pi(z))=\nu(x)$, and by the first paragraph $\pi(z)$ lies on $H'_L$ if and only if $\nu(x)$ lies on $L$, that is, $\nu(x)\in L\otimes\Frac S$.
\end{proof}

The hypothesis that $S$ is a domain cannot be dropped. For $n=1$, $m_1=q$, $L=0$ and $z=\varepsilon$ in $C[\varepsilon]/(\varepsilon^q)$ we have $\nu(\log_Gz)=0$, but $z$ does not lie on $H_0=\{0\}$.

\begin{corollary}[special closure]\label{cor:closure}
Let $X\subseteq G_C$ be irreducible. There is a smallest special subgroup $J_X$ such that $X\subseteq x_0+J_X$ for some, equivalently every, $x_0\in X$. If $b\in X$ is a smooth point, $S=\widehat{\mathcal O}_{X,b}$ and $x=\log_G(y)$ for the germ $y$ of $X-b$ at $0$, then $J_X=H_{L_x}$. The translate $\langle X\rangle=x_0+J_X$ is the smallest weakly special subvariety containing $X$.
\end{corollary}

\begin{proof}
If $X\subseteq s+H$ with $H$ special and $x_0\in X$, then $s+H=x_0+H$. So the special subgroups $H$ with $X-x_0\subseteq H$ do not depend on $x_0$. They are closed under intersection by Lemma~\ref{lem:structure}(d), since $X-x_0$ is irreducible and contains $0$. Since $\mathcal O_{X,b}\to\widehat{\mathcal O}_{X,b}$ is injective, $X-b\subseteq H_L$ holds if and only if the germ $y$ lies on $H_L$. By Lemma~\ref{lem:formal} this means $\nu(x)\in L\otimes\Frac S$, that is, $L_x\subseteq L$.
\end{proof}

\begin{proposition}\label{prop:parametric}
For $0\leq d\leq n$ the incidence $\mathcal Z_d=\{(x,L')\in\A^n\times\Gr(d,n):\nu(x)\in L'\}$ is closed and defined over $\kb$, and its defining equations have degree at most $M$ in $x$. Its fibre over every $L'$ is irreducible of dimension $d$. The special subgroups of dimension $d$ correspond to the $E$-rational points of the closed subvarieties $\prod_\lambda\Gr(d_\lambda,I_\lambda)$ of $\Gr(d,n)$, one for each decomposition $d=\sum_\lambda d_\lambda$.
\end{proposition}

\begin{proof}
$\mathcal Z_d$ is the preimage of the tautological incidence under the finite morphism $\nu\times\mathrm{id}$, and $\nu$ is a universal homeomorphism.
\end{proof}

This is the analogue of the fact, used by Kirby, that the subgroups of a vector group form a parametric family \cite[proof of Theorem~4.6]{kirby-2009-exponential-differential-equations}. For tori in characteristic $p$ nothing like it holds. The graph of the $Q$-th power map is linear on the Lie side only through the exponent $Q$, which tends to $0$ in $\mathbb Z_p$.

\subsection{An example}

\begin{example}\label{ex:BNS}
Let $D(Z)=\theta^{1/q}Z+Z^q$ and let $\chi$ be the Drinfeld module with $\chi_T=D^{\circ q}$. It has rank $q$, coefficients in $\kb$, endomorphism field $k(\theta^{1/q})$ and $e_\chi(x)^q=e_C(x^q)$, where $C$ is the Carlitz module. This is the converse construction of \cite[Section~9]{todorov-2026-unified-schanuel}. Let $G=\chi\times C$. The lattice of $\chi$ is stable under $\Fq[\theta^{1/q}]$, so $\chi^*=\chi$ and $\chi^\natural=D^{(q)}=C$. There is one class, with $m=(q,1)$, $\beta=(1,1)$ and $\nu(x,y)=(x^q,y)$. The one-dimensional $E$-rational subspaces are the lines $\{v=cu\}$ with $c\in k$ and the axis $\{u=0\}$. For $c\in k^\times$ the special curve is $H_c=\{(e_\chi(x),e_C(cx^q))\}$. For $c=1$ it is $\{v=u^q\}$, with $S_L=\{y=x^q\}$, which are the subgroup and the curve of \cite[Example~3.5]{bns-2026-pila-zannier-drinfeld}. The subgroup $v=u^q$ is not stable under $\Phi_T$, because $\chi_T(u)^q=C_T^{\circ q}(u^q)=C_{T^q}(u^q)\neq C_T(u^q)$. In \cite{bns-2026-pila-zannier-drinfeld} the factors have lattices $\Fq[\theta^{1/q}]$ and $A$, hence transcendental coefficients. Scaling the coordinates by $\widetilde\pi^{1/q}$ and $\widetilde\pi$, where $\widetilde\pi$ is the Carlitz period, carries their example to this one and preserves the curve $v=u^q$.
\end{example}

\section{Ax-Schanuel and Ax-Lindemann for products}\label{sec:AS}

\subsection{The formal theorem}

\begin{theorem}[formal Ax-Schanuel]\label{thm:formalAS}
Let $(S,x)$ be a formal family of dimension $h$ over an algebraically closed field $C\supseteq\kb$. Then
\[
 \trdeg_CC\bigl(x,e_G(x)\bigr)\geq h+\dim L_x .
\]
If $(S,x)$ lies on $W\subseteq\A^n\times\A^n$, then $\dim W\geq h+\dim L_x$. If moreover $\dim W<h+n$, then $e_G(x)$ lies on $H_L$ for an $E$-rational $L$ with $\codim L\geq h+n-\dim W$.
\end{theorem}

\begin{proof}
Put $u_i=\beta_ix_i^{m_i}$. In each class $\lambda$ we order $I_\lambda$ by decreasing $m_i$ and select $i$ when $u_i$ is not in the $E_\lambda$-span of the $u_j$ selected before. By \eqref{eq:dimLx} the number of selected indices is $\dim L_x$. For an unselected $i\in I_\lambda$ we have $u_i=\sum_jc_ju_j$ with $c_j\in E_\lambda$, the sum running over selected $j\in I_\lambda$ with $m_j\geq m_i$. Since $C$ is perfect, $S$ is a domain of characteristic $p$ and $m_j/m_i$ is a power of $p$, this gives
\[
 x_i=\sum_j\bigl(c_j\beta_j/\beta_i\bigr)^{1/m_i}x_j^{m_j/m_i}.
\]
So the selected $x_j$ alone topologically generate $S$, and they form a formal family of dimension $h$. We apply Theorem~\ref{thm:main} to the selected indices. Their $u_j$ are independent in each class, so $d_{\lambda j}$ is the number of selected $i\in I_\lambda$ with $m_i\geq j$, and $\sum_\lambda n_\lambda\sum_jd_{\lambda j}=\sum_{\mathrm{sel}}n_{\lambda(i)}m_i=\sum_{\mathrm{sel}}r_i$. Each observation $\Y_{\phi_i,1}(x_i)$ is generated over $C(x_i,e_{\phi_i}(x_i))$ by $r_i-1$ of its quasi-logarithms. Hence
\[
 \trdeg_CC(x,e_G(x))\geq\trdeg_CC(x_i,e_{\phi_i}(x_i):i\text{ selected})\geq h+\sum_{\mathrm{sel}}r_i-\sum_{\mathrm{sel}}(r_i-1)=h+\dim L_x .
\]
The second assertion follows from \eqref{eq:trdegdim}, and the third from Lemma~\ref{lem:formal} applied to $z=e_G(x)$ and $L=L_x$.
\end{proof}

\subsection{The analytic theorem}

\begin{theorem}[analytic Ax-Schanuel]\label{thm:analyticAS}
Let $W\subseteq\Lie G\times G$ be algebraic over $\Cinf$, let $\mathbb B\subseteq\Cinf^n$ be a closed polydisc with radii in $|\Cinf^\times|$, and let $Y$ be an irreducible component of the analytic set $\{u\in\mathbb B:(u,e_G(u))\in W\}$. Let $L_Y$ be the smallest $E$-rational subspace with $Y\subseteq a+S_{L_Y}$ for $a\in Y$. Then
\[
 \dim W\geq\dim Y+\dim L_Y=\dim Y+\dim\langle e_G(Y)\rangle .
\]
In particular, if $\dim W<\dim Y+n$, then $e_G(Y)$ lies in a proper weakly special subvariety.
\end{theorem}

\begin{proof}
We follow the proof of \cite[Corollary~7]{todorov-2026-unified-schanuel}. Let $\mathcal A$ be the affinoid algebra of $Y$, let $h=\dim Y$, and let $\fm$ be a maximal ideal of height $h$, the ideal of a point $a\in Y$. Let $\mathcal O$ be the quotient of the completion of $\mathcal A_\fm$ by a minimal prime with $\dim\mathcal O=h$. Then $x=U-a$, where $U$ are the coordinates, topologically generates $\mathcal O$. The map $\mathcal A\to\mathcal O$ is injective, because completion is flat and so every minimal prime of the completion contracts to $0$. Since $e_G$ is entire and additive, its Taylor expansion at $a$ is $e_G(a)+e_G(x)$, where $e_G(x)$ is formal substitution. So $(a+x,e_G(a)+e_G(x))$ is a point of $W$ over $\Frac\mathcal O$, and $\trdeg_{\Cinf}\Cinf(x,e_G(x))\leq\dim W$. Theorem~\ref{thm:formalAS} with $C=\Cinf$ gives $\dim W\geq h+\dim L_x$. Since $\nu(x)=\nu(U)-\nu(a)$, an $E$-rational linear form kills $\nu(x)$ in $\mathcal O$ if and only if the corresponding function on $Y$ vanishes. Hence $L_x=L_Y$. For the equality $\dim L_Y=\dim\langle e_G(Y)\rangle$, note that $e_G^{-1}(e_G(a)+H_L)=a+S_L+\Lambda_G$ is a locally finite union of translates of $S_L$ by Lemma~\ref{lem:structure}(c), so the irreducible $Y$ lies in one of them, namely $a+S_L$.
\end{proof}

Working in setting (F) with $C=\Cinf$ is what allows $W$ to be defined over $\Cinf$.

\subsection{Ax-Lindemann}

\begin{theorem}[Ax-Lindemann]\label{thm:AL}
Let $V\subseteq G$ be algebraic over $\Cinf$, let $Z\subseteq\Lie G$ be irreducible algebraic, let $a\in Z$, and let $\mathbb B$ be a polydisc about $a$ with radii in $|\Cinf^\times|$ such that $e_G(Z\cap\mathbb B)\subseteq V$. Put $L=L_Z$. Then $Z\subseteq a+S_L$ and $e_G(a)+H_L\subseteq V$. If $Z$ is a maximal irreducible algebraic subvariety with $e_G(Z)\subseteq V$, then $Z=a+S_L$ and $e_G(Z)=e_G(a)+H_L$ is a weakly special subvariety contained in $V$.
\end{theorem}

\begin{proof}
By definition of $L_Z$ we have $Z\subseteq a+S_L$, hence $e_G(Z)\subseteq e_G(a)+H_L$. Let $Z_0$ be an irreducible component of $Z\cap\mathbb B$ through $a$ of dimension $\dim Z$. Its Zariski closure is $Z$, so $L_{Z_0}=L$. The Zariski closure of $e_G(Z_0)$ is irreducible. Let $V'$ be an irreducible component of $V\cap(e_G(a)+H_L)$ containing it. We apply Theorem~\ref{thm:analyticAS} to $W=Z\times V'$ and the component $Y$ of $\{u\in\mathbb B:(u,e_G(u))\in W\}$ that contains $Z_0$. Then $\dim Y=\dim Z$ and $L_Y\supseteq L$, so $\dim Z+\dim V'\geq\dim Z+\dim L$ and $\dim V'\geq\dim H_L$. As $V'$ is irreducible and contained in $e_G(a)+H_L$, we get $V'=e_G(a)+H_L$. In the maximal case, $a+S_L$ is algebraic, contains $Z$ and maps into $V$, so $Z=a+S_L$.
\end{proof}

\subsection{Intrinsic characterization and sub-modules}

\begin{proposition}\label{prop:intrinsic}
Let $C\supseteq\kb$ be algebraically closed and let $H\subseteq G_C$ be a connected algebraic subgroup of dimension $d$. Let $z$ be the generic formal point of $\widehat H_0$ and $x=\log_G(z)$. Then the locus of $(x,z)$ over $C$ has dimension at least $2d$, with equality if and only if $H$ is special. Over $\Cinf$, $H$ is special if and only if the germ at $0$ of the analytic set $e_G^{-1}(H)$ is the germ of an algebraic subvariety of $\Lie G$. In particular the class of special subgroups does not depend on the choices made in Section~\ref{ssec:norm}.
\end{proposition}

\begin{proof}
The completed local ring $S$ of $H$ at $0$ is topologically generated by $z$, hence by $x$, so $(S,x)$ is a formal family of dimension $d$. By Lemma~\ref{lem:formal}, $z$ lies on $H_{L_x}$, so $H\subseteq H_{L_x}$ and $\dim L_x\geq d$. Theorem~\ref{thm:formalAS} gives that the locus has dimension at least $d+\dim L_x\geq2d$. If the locus has dimension $2d$, then $\dim L_x=d$ and $H=H_{L_x}$. Conversely, if $H=H_L$, then the locus lies in $S_L\times H_L$, of dimension $2d$. For the analytic form, the germ of $e_G^{-1}(H_L)$ is that of $S_L$ by Lemma~\ref{lem:structure}(c). Conversely, if the germ of $e_G^{-1}(H)$ is the germ of an algebraic set, then some irreducible component $Z$ of that set through $0$ has the whole germ, because the germ is smooth and irreducible, and $\dim Z=d$. Then $x$ lies on $Z$, so the locus lies in $Z\times H$ and has dimension $2d$.
\end{proof}

So the special subgroups are exactly the bi-algebraic subgroups.

\begin{proposition}\label{prop:submodules}
\begin{enumerate}
\item[(a)] Let $C\supseteq\kb$ be algebraically closed, $a\in A\setminus\Fq$, and let $H\subseteq G_C$ be a connected algebraic subgroup with $\Phi_a(H)\subseteq H$. Then $H$ is a sub-$\Phi$-module and is special. In particular every sub-$\Phi$-module is special.
\item[(b)] A special subgroup $H_L$ is a sub-$\Phi$-module if and only if $L$ is the sum of its intersections with the blocks $C^{I_{\lambda,\mu}}$, where $I_{\lambda,\mu}=\{i\in I_\lambda:m_i=\mu\}$.
\item[(c)] The special subgroups are exactly the sub-$\Phi$-modules if and only if the $m_i$ are constant on each class $I_\lambda$, if and only if any two factors with isogenous normalizations have the same rank, if and only if any two factors with isogenous normalizations are isogenous.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Let $\alpha=a(\theta)$, which is transcendental over $\Fq$, and let $T_H=\Lie H$. The formal germ $\widehat X=\log_G(\widehat H_0)$ is smooth with tangent space $T_H$, and $\alpha\widehat X\subseteq\widehat X$ because $\log_G\circ\Phi_a=\alpha\log_G$. Write $\widehat X$ as the graph of a formal map $f$ from $T_H$ to a complement, and decompose $f=\sum_{j\geq2}f_j$ into homogeneous parts. Then $f(\alpha t)=\alpha f(t)$ gives $\alpha^jf_j=\alpha f_j$, and $\alpha^{j-1}\neq1$, so $f=0$. Thus $\widehat X$ is the formal germ of the linear space $T_H$, which is stable under $\theta$. Hence $\Phi_T(\widehat H_0)=e_G(\theta\widehat X)\subseteq\widehat H_0$, and $\Phi_T(H)\subseteq H$. Moreover the point $x=\log_G(z)$ of Proposition~\ref{prop:intrinsic} lies on $T_H$, so its locus lies in $T_H\times H$, of dimension $2d$, and $H$ is special.

(b) Since $\Phi_T\circ e_G=e_G\circ\theta$, Lemma~\ref{lem:structure}(c) shows that $H_L$ is $\Phi_T$-stable if and only if $\theta S_L=S_L$. As $\nu(\theta x)=\operatorname{diag}(\theta^{m_i})\nu(x)$, this means that $L$ is stable under $\operatorname{diag}(\theta^{m_i})$, which is diagonalizable with the distinct eigenvalues $\theta^\mu$ on the blocks. The intersections of $L$ with the blocks are again $E$-rational.

(c) The first equivalence follows from (b), because $u_i=u_j$ with $m_i\neq m_j$ in one class gives a special subgroup that does not split. The second follows from $r_i=m_in_\lambda$. For the third, isogenous modules have the same endomorphism field and hence the same $m$. Conversely, if $m_i=m_j=m$ and $c\Lambda_{\phi_i^\natural}\subseteq\Lambda_{\phi_j^\natural}$, then taking $m$-th roots in \eqref{eq:midentity} gives $c^{1/m}\Lambda_{\phi_i^*}\subseteq\Lambda_{\phi_j^*}$. So $\phi_i^*$ and $\phi_j^*$ are isogenous, and so are $\phi_i$ and $\phi_j$.
\end{proof}

\begin{remark}\label{rem:BNS}
For two factors of equal rank $r$ with isogenous normalizations we have $r/m_1=n_\lambda=r/m_2$. So the condition of Proposition~\ref{prop:submodules}(c) holds, the special subgroups are the sub-$\Phi$-modules, and Theorem~\ref{thm:AL} becomes \cite[Theorem~3.1]{bns-2026-pila-zannier-drinfeld} for modules with algebraic coefficients, with connected sub-modules. Theorems~\ref{thm:analyticAS} and~\ref{thm:AL} are invariant under coordinatewise scalings $u_i\mapsto c_iu_i$ with $c_i\in\Cinf^\times$, since $e_{c\Lambda}(cx)=ce_\Lambda(x)$. They therefore hold for every product of modules each of which is isomorphic over $\Cinf$ to a module over $\kb$. This covers all modules of rank one and the factors of \cite[Example~3.5]{bns-2026-pila-zannier-drinfeld}.
\end{remark}

\section{Uniform Ax-Schanuel}\label{sec:uniform}

\subsection{Statement}

For a class $\lambda$ and $c=(c_i)\in E_\lambda^{I_\lambda}$ let $\ell_c(X)=\sum_{i\in I_\lambda}c_i\beta_iX_i^{m_i}$, an additive polynomial over $\kb$. A tuple $R=(R_\lambda)_\lambda$ of $E_\lambda$-subspaces $R_\lambda\subseteq E_\lambda^{I_\lambda}$ is a \emph{relation system}, of rank $|R|=\sum_\lambda\dim_{E_\lambda}R_\lambda$. A tuple $x$ in a ring containing $\kb$ \emph{satisfies} $R$ if $\ell_c(x)=0$ for all $c\in R_\lambda$ and all $\lambda$. Relation systems and $E$-rational subspaces correspond by taking annihilators, $L=R^\perp$, with $\dim L=n-|R|$, and a tuple $x$ in a domain satisfies $R$ if and only if $\nu(x)\in L$. The largest relation system $R(x)$ satisfied by $x$ corresponds to $L_x$, and Theorem~\ref{thm:formalAS} reads
\begin{equation}\label{eq:AS}
 \trdeg_CC(x,e_G(x))\geq h+n-|R(x)| .
\end{equation}

\begin{theorem}[uniform Ax-Schanuel]\label{thm:UAS}
Let $P$ be a variety over $\kb$ and $W\subseteq\A^n\times\A^n\times P$ a closed subset over $\kb$, with fibres $W_c$. There is a finite set $\cL_W$ of $E$-rational subspaces, containing $\Lie\Gn$, with the following property. Let $C\supseteq\kb$ be algebraically closed, $c\in P(C)$, $a,b\in C^n$, and let $(S,x)$ be a formal family over $C$ of dimension $h$ such that the equations of $W_c$ vanish at $(a+x,b+e_G(x))$. Then there is $L\in\cL_W$ with
\[
 \nu(x)\in L\otimes_C\Frac S\qquad\text{and}\qquad h+\dim L\leq\dim W_c .
\]
Equivalently, with $t=h+n-\dim W_c$, the tuple $x$ satisfies a relation system $R$ with $R^\perp\in\cL_W$ and $|R|\geq t$.
\end{theorem}

When $t\leq0$ the subspace $L=\Lie\Gn$ works, so the content lies in atypical families. By Lemma~\ref{lem:formal}, the conclusion says that the formal point lies in the translate by $(a,b)$ of the algebraic subgroup $S_L\times H_L$ of $\Lie G\times G$.

\begin{theorem}\label{thm:UASgeneral}
Let $K_0\supseteq\kb$ be algebraically closed, let $P$ be a variety over $K_0$, and let $\cW\subseteq\A^n\times\A^n\times P$ be a constructible subset over $K_0$, with fibres $W_c$. There is a finite set $\cL$ of $E$-rational subspaces with the following property. Let $C\supseteq K_0$ be algebraically closed, $c\in P(C)$, $a,b\in C^n$, and let $(S,x)$ be a formal family over $C$ of dimension $h$ such that $f(a+x,b+e_G(x))=0$ for every polynomial $f$ over $C$ vanishing on $W_c$. Then there is $L\in\cL$ with $\nu(x)\in L\otimes\Frac S$ and $h+\dim L\leq\dim W_c$.
\end{theorem}

\begin{proof}
We cover $P$ by finitely many affine opens and treat each separately, since a finite union of finite lists is finite. Let $\kappa$ be the tuple of coefficients of a description of $\cW$ over one affine open, as a Boolean combination of zero sets, together with the coefficients of the equations of the open. Replacing these coefficients by new variables gives a constructible family over $\kb$ whose fibre over $(\kappa,c)$ is $W_c$. So we may assume that $K_0=\kb$ and that $P$ is affine.

We stratify $P$ by Noetherian induction. Assume that $P$ is irreducible and write $\cW=\bigcup_j\cW_j$ with $\cW_j$ irreducible and locally closed. Removing the closures of the images of the $\cW_j$ that do not dominate $P$ leaves a dense open $U$ over which each $\cW_j$ is empty or dominant. Let $\overline{\cW_j}$ be the closure of $\cW_j$ in $\A^{2n}\times U$ and $B_j=\overline{\cW_j}\setminus\cW_j$. The generic fibre of $B_j$ has smaller dimension than that of $\cW_j$. There is a dense affine open $U'\subseteq U$ over which every fibre of $\cW_j$, $\overline{\cW_j}$ and $B_j$ has the dimension of the corresponding generic fibre or is empty \cite[Tag~05F7]{stacks-project}. Over $U'$ let $V=\bigcup_j\overline{\cW_j}$. Then $W_c\subseteq V_c$ and $\dim V_c=\dim W_c$, over every algebraically closed field by \cite[Tag~05F8]{stacks-project}. We continue with $P\setminus U'$.

On each stratum we apply Theorem~\ref{thm:UAS} to the closed set $V$ and take the union of the lists. A polynomial vanishing on $V_c\supseteq W_c$ vanishes on $W_c$, so the formal point satisfies the equations of $V_c$, and Theorem~\ref{thm:UAS} gives $L$ with $h+\dim L\leq\dim V_c=\dim W_c$.
\end{proof}

\begin{remark}\label{rem:caseb}
The Carlitz modules $C^{(r)}$ over $\F_{q^r}[T]$ are covered by Theorem~\ref{thm:UAS} after restriction of scalars to $A$, with endomorphism field $k_r=\F_{q^r}(\theta)$ and $m=1$. So Theorem~\ref{thm:UAS} holds for $\prod_iC^{(r_i)}$ with relations over the fields $k_{r_i}$, which is the uniform form of the Ax-Schanuel theorem for Carlitz exponentials of several ranks \cite{todorov-2026-carlitz-ax-schanuel} at length one.
\end{remark}

\begin{corollary}[uniform analytic form]\label{cor:uniformanalytic}
Let $(W_c)_{c\in P}$ be a parametric family over $\kb$ in $\A^n\times\A^n$, let $c\in P(\Cinf)$, and let $Y$ be an irreducible component of $\{u\in\mathbb B:(u,e_G(u))\in W_c\}$ for a closed polydisc $\mathbb B$ with radii in $|\Cinf^\times|$. Then there is $L\in\cL_W$ with $\dim Y+\dim L\leq\dim W_c$ such that $Y\subseteq y+S_L$ and $e_G(Y)\subseteq e_G(y)+H_L$ for $y\in Y$.
\end{corollary}

\begin{proof}
Take the formal family $\mathcal O$ at a point $a$ of $Y$ as in the proof of Theorem~\ref{thm:analyticAS}, with $b=e_G(a)$, and apply Theorem~\ref{thm:UAS}. The relations $\ell_c$ then hold on $Y$, because $\mathcal A\to\mathcal O$ is injective.
\end{proof}

The rest of this section proves Theorem~\ref{thm:UAS}.

\subsection{Coefficientwise ultraproducts of germs}\label{ssec:gap}

A natural approach is to write a sequence of counterexamples as germs $x_N\in C_N[[Y_1,\ldots,Y_h]]^n$ and to form the ultraproduct coefficient by coefficient. The equations of $W$ pass to the limit, because each coefficient of $f(a+x,b+e_G(x))$ is a polynomial over $\kb$ in finitely many coefficients of $x$, and the dimension does not drop. However, the limit can satisfy linear relations that no member satisfies. For $x_N=(s,s+s^N)$ every truncation of order at most $N$ satisfies $x_1=x_2$, so the coefficientwise limit is $(s,s)$, while no $x_N$ satisfies $x_1=x_2$. In characteristic zero one bounds the orders of such relations by moving to a generic point, where every nonzero element of the span of the $u_i$ has order one. In characteristic $p$ the order at a generic point is $p^e$, where $e$ is the largest exponent for which $\ell_c(x_N)$ is a $p^e$-th power, and for $x_N=(z,z^{p^N})$ this exponent is unbounded. We therefore keep the unbounded inseparability visible as a large constant field and remove it one scale at a time.

\subsection{Hasse-Schmidt fields and the exponential}

Fix $h\geq1$ and variables $t=(t_1,\ldots,t_h)$. A \emph{Hasse-Schmidt field of rank $h$ over $\kb$} is a field $K\supseteq\kb$ with a ring homomorphism $D:K\to K[[t]]$ such that $D(f)\equiv f$ modulo $(t)$ for all $f$ and $D(f)=f$ for $f\in\kb$. We write $D(f)=\sum_\alpha D^{(\alpha)}(f)t^\alpha$ and $\delta_k=D^{(\varepsilon_k)}$ for the unit vectors $\varepsilon_k$. The $\delta_k$ are derivations of $K$. The \emph{constant field} is $K^D=\{f:D(f)=f\}$, a subfield containing $\kb$. The \emph{Jacobian rank} of $x\in K^n$ is the rank of the matrix $(\delta_kx_i)$. No iterativity is needed.

Let $\psi_1,\ldots,\psi_s$ be Drinfeld modules with coefficients in $\kb$. A pair $(x,z)\in K^s\times K^s$ is an \emph{exponential pair} if
\begin{equation}\label{eq:HSE}
 D(z_i)=z_i+e_{\psi_i}\bigl(D(x_i)-x_i\bigr)\qquad(1\leq i\leq s).
\end{equation}
The right side converges $t$-adically. Since Frobenius is additive on $K[[t]]$, the coefficient of $t^\alpha$ in \eqref{eq:HSE} for $\alpha\neq0$ reads $D^{(\alpha)}(z_i)=\sum_jc_{i,j}(D^{(\alpha/q^j)}x_i)^{q^j}$, where $e_{\psi_i}=\sum_jc_{i,j}Z^{q^j}$ and the sum runs over the $j$ with $q^j$ dividing $\alpha$. So \eqref{eq:HSE} is a countable conjunction of identities with finitely many terms and coefficients in $\kb$.

Since $D$ is a ring homomorphism, $D(g^{p^e})=\sum_\alpha(D^{(\alpha)}g)^{p^e}t^{p^e\alpha}$, so $D$ maps $K^{p^e}$ into $K^{p^e}[[t^{p^e}]]$. Substituting $t$ for $t^{p^e}$ defines the \emph{Frobenius rescaling}
\[
 D_{[e]}:K^{p^e}\to K^{p^e}[[t]],\qquad D_{[e]}^{(\alpha)}(f)=D^{(p^e\alpha)}(f),
\]
which is again a Hasse-Schmidt structure of rank $h$ over $\kb=\kb^{p^e}$ on the field $K^{p^e}$. It is not the restriction of $D$.

\begin{lemma}\label{lem:HSE}
Let $S$ be a complete local domain containing $\kb$, with fraction field $K$ and maximal ideal $\fm$, and let $D$ be a Hasse-Schmidt structure on $K$. For every additive power series $e(Z)=\sum_jc_jZ^{q^j}$ with $c_j\in\kb$ and every $z\in\fm$,
\[
 D(e(z))=e(z)+e\bigl(D(z)-z\bigr).
\]
In particular $(x,e_G(x))$ is an exponential pair for every $x\in\fm^n$.
\end{lemma}

\begin{proof}
Fix $N$ and split $e=e_{<N}+e_{\geq N}$. Since $\kb$ is perfect and Frobenius commutes with convergent sums in $S$, the tail is a $q^N$-th power, namely $e_{\geq N}(z)=\bigl(\sum_{j\geq N}c_j^{1/q^N}z^{q^{j-N}}\bigr)^{q^N}$. By the rescaling formula $D(e_{\geq N}(z))\equiv e_{\geq N}(z)$ modulo $(t)^{q^N}$. The head is an additive polynomial over $\kb$, so $D(e_{<N}(z))=e_{<N}(z)+e_{<N}(D(z)-z)$. Finally $e(D(z)-z)-e_{<N}(D(z)-z)$ lies in $(t)^{q^N}$, because $D(z)-z\in(t)$. So both sides agree modulo $(t)^{q^N}$ for every $N$.
\end{proof}

No continuity of $D$ is needed. The tails of an additive series with coefficients in a perfect field are high $p$-th powers, and this replaces the algebraic differential equation used in Kirby's argument.

\begin{lemma}\label{lem:HSformal}
Let $(S,x)$ be a formal family of dimension $h\geq1$ over an algebraically closed field $C\supseteq\kb$, with fraction field $K$, and let $S'$ be the integral closure of $S$ in $K$. There is a $C$-linear Hasse-Schmidt structure $D$ of rank $h$ on $K$ with the following properties.
\begin{enumerate}
\item[(i)] The Jacobian rank of $x$ is $h$.
\item[(ii)] $\bigcap_k\ker\delta_k=K^p$.
\item[(iii)] $S'$ is a complete local domain, finite over $S$, with residue field $C$, and $\fm_{S'}\cap\bigcap_eK^{p^e}=0$. Moreover $K^D=C$.
\end{enumerate}
\end{lemma}

\begin{proof}
Since $C[[X]]=\bigoplus_{\beta}C[[X]]^pX^\beta$, the sum over exponent vectors $\beta$ with entries less than $p$, we have $S=S^p[x]$ and $K=K^p(x)$. So the differentials $dx_i$ span $\Omega_K=\Omega_{K/K^p}$.

We choose $w_j=a_j\cdot x$ with $a_j\in C^n$, one at a time, such that $\dim S/(w_1,\ldots,w_j)=h-j$ and $dw_1,\ldots,dw_j$ are $K$-independent. Given $w_1,\ldots,w_j$ with $j<h$, the vectors $a$ for which $a\cdot x$ lies in some minimal prime of $S/(w_1,\ldots,w_j)$ form finitely many proper subspaces of $C^n$, because the $x_i$ generate the maximal ideal and no minimal prime is maximal. The vectors $a$ with $\sum_ia_i\,dx_i$ in the span of $dw_1,\ldots,dw_j$ form a subspace, which is proper as long as $\dim\Omega_K>j$. Since $C$ is infinite, we can choose $a_{j+1}$ outside all of them, and the dimension drops by one \cite[Tag~00KW]{stacks-project}. For $j=h$ we get $\dim S/(w)=0$, so $S$ is finite over the power series ring $C[[w]]$ by Krull's intersection theorem and complete Nakayama \cite[Tags~00IP and~031D]{stacks-project}. Let $F=\Frac C[[w]]$. Then $w$ is a $p$-basis of $F$, $K/F$ is finite and $[K:K^p]=[F:F^p]=p^h$, so $\dim\Omega_K=h$ and the choice above was possible for all $j<h$. (One first runs the construction with the first condition only to obtain this dimension.) So $dw_1,\ldots,dw_h$ is a basis of $\Omega_K$, $w$ is a $p$-basis of $K$, $\Omega_{K/F}=0$ and $K/F$ is separable \cite[Tags~07P2 and~090W]{stacks-project}.

On $C[[w]]$ put $D(f)=f(w+t)$. It extends to $F$, and by Hensel's lemma in $K[[t]]$, applied to the minimal polynomial of a primitive element of the separable extension $K/F$, uniquely to $K$. Now $\delta_k(w_j)$ is $1$ for $j=k$ and $0$ otherwise, so $\delta_1,\ldots,\delta_h$ form a basis of the $h$-dimensional space of derivations of $K$. A derivation that kills $x$ kills $K^p(x)=K$, which gives (i). An element $f\notin K^p$ has $df\neq0$, so some derivation does not kill it, which gives (ii).

By Nagata's theorem, $S'$ is finite over $S$ \cite[Tag~0335]{stacks-project}. It is local, because $S$ is henselian and a finite algebra over a henselian local ring is a product of local rings \cite[Tags~04GM and~04GG]{stacks-project}, and its residue field is finite over $C$, hence equal to $C$. If $u\in\fm_{S'}$ is a $p^e$-th power $g^{p^e}$ in $K$, then $g\in\fm_{S'}$ because $S'$ is normal, so $u\in\fm_{S'}^{p^e}$, and Krull's intersection theorem gives $\fm_{S'}\cap\bigcap_eK^{p^e}=0$. By (ii) and the rescaling formula, $K^D\subseteq\bigcap_eK^{p^e}$. An element of $\bigcap_eK^{p^e}$ has valuation divisible by every $p^e$, hence zero, at every height one prime of $S'$, so it lies in $S'$ \cite[Tag~031T]{stacks-project}. Subtracting its residue in $C$ gives an element of $\fm_{S'}\cap\bigcap_eK^{p^e}=0$.
\end{proof}

\subsection{Ax-Schanuel for Hasse-Schmidt fields}

For a Hasse-Schmidt field $(K,D)$ with constant field $F$ and $x\in K^n$, let $R_F(x)$ be the relation system of $x$ modulo $F$, consisting of the $c$ with $\ell_c(x)\in F$.

\begin{theorem}\label{thm:HSAS}
Let $(K,D)$ be a Hasse-Schmidt field of rank $h$ over $\kb$ with constant field $F$, let $(x,z)$ be an exponential pair for $\phi_1,\ldots,\phi_n$, and let $\rho$ be the Jacobian rank of $x$. Then
\[
 \trdeg_FF(x,z)\geq\rho+n-|R_F(x)| .
\]
\end{theorem}

\begin{proof}
Let $\Omega$ be an algebraic closure of $K$ and regard $D$ as a map $K\to\Omega[[t]]$. Put $\xi=D(x)-x\in t\Omega[[t]]^n$ and let $S$ be the image of $\Omega[[X]]\to\Omega[[t]]$, $X\mapsto\xi$, which is a formal family over $\Omega$. Choose $\rho$ linear combinations of the $\xi_i$ with independent linear parts in $t$. They are part of a regular system of parameters of $\Omega[[t]]$, so the length of $S/\fm_S^j$ is at least $\binom{j+\rho-1}{\rho}$ and $\dim S\geq\rho$. By \eqref{eq:HSE}, $e_G(\xi)=D(z)-z$. Since the $m_i$ are powers of $p$ and the coefficients of $\ell_c$ lie in $\kb$, we have $\ell_c(\xi)=D(\ell_c(x))-\ell_c(x)$, which vanishes exactly when $\ell_c(x)\in F$. So $R(\xi)=R_F(x)$, and \eqref{eq:AS} over $\Omega$ gives $\trdeg_\Omega\Omega(\xi,e_G(\xi))\geq\rho+n-|R_F(x)|$. On the other hand $\Omega(\xi,e_G(\xi))=\Omega(D(x),D(z))$, and the restriction of $D$ to $F[x,z]$ is an injective $F$-algebra homomorphism, because $D(f)$ has constant term $f$. Hence $\trdeg_\Omega\Omega(D(x),D(z))\leq\trdeg_FF(D(x),D(z))=\trdeg_FF(x,z)$.
\end{proof}

For a formal family with the structure of Lemma~\ref{lem:HSformal} we have $F=C$, and Theorem~\ref{thm:HSAS} recovers \eqref{eq:AS}. Its point is that it holds in every Hasse-Schmidt field, in particular in ultraproducts, whose constant fields are large. We also apply it to tuples of representatives $\psi_\lambda$, with repetitions. For such a tuple the normalization data can be taken trivial, with all $m_i=1$ and $\beta_i=1$, and the relation systems are the $E_\lambda$-linear relations among the arguments attached to the same class.

\subsection{Ultraproducts and Frobenius scales}

Let $\cU$ be a nonprincipal ultrafilter on $\mathbb N$. For each $N$ let $(S_N,x_N)$ be a formal family over an algebraically closed field $C_N\supseteq\kb$, of dimension $h\geq1$ independent of $N$, with fraction field $K_N$ and a Hasse-Schmidt structure $D_N$ as in Lemma~\ref{lem:HSformal}. Let $K^*=\prod K_N/\cU$ and $\sC=\prod C_N/\cU$, an algebraically closed field containing $\kb$ diagonally. Define $D^*:K^*\to K^*[[t]]$ coefficientwise by $D^*([f_N])=\sum_\alpha[D_N^{(\alpha)}f_N]t^\alpha$. Each condition in the definition of a Hasse-Schmidt structure is, coefficient by coefficient, an identity with finitely many terms, so by \L{}o\'s's theorem $(K^*,D^*)$ is a Hasse-Schmidt field of rank $h$ over $\kb$ whose constant field contains $\sC$. The structure $D^*$ takes values in $K^*[[t]]$, not in an ultraproduct of power series rings, so no countable completeness is needed. For a sequence of scales $e=(e_N)$ let $K^*_e=\prod K_N^{p^{e_N}}/\cU$ and $D^*_e([f_N])=\sum_\alpha[D_N^{(p^{e_N}\alpha)}f_N]t^\alpha$, the ultraproduct of the rescaled structures. For $w_N\in\fm_{S_N}$ we write $w=[w_N]$ and $e_\psi(w)=[e_\psi(w_N)]$. An $E_\lambda$-linear relation holds in $K^*$ if and only if it holds for $\cU$-almost all $N$, because its coefficients are fixed elements of $\kb$. We call such relations \emph{honest}.

\begin{lemma}\label{lem:ultra}
\begin{enumerate}
\item[(a)] $(x^*,e_G(x^*))$ is an exponential pair in $(K^*,D^*)$, and the Jacobian rank of $x^*$ is at least $h$.
\item[(b)] If $u_N\in\fm_{S_N}\cap K_N^{p^{e_N}}$ for $\cU$-almost all $N$, then $u$ and $e_\psi(u)$ lie in $K^*_e$, and $(u,e_\psi(u))$ is an exponential pair for $\psi$ in $(K^*_e,D^*_e)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By Lemma~\ref{lem:HSE} each coefficient of \eqref{eq:HSE} holds in every $K_N$, hence in $K^*$. A fixed $h\times h$ minor of $(\delta_kx_{i,N})$, one of finitely many, is nonzero for $\cU$-almost all $N$ by Lemma~\ref{lem:HSformal}(i), hence nonzero in $K^*$. (b) Write $u_N=g^{p^e}$ with $e=e_N$. By Lemma~\ref{lem:HSformal}(iii), $g$ lies in the maximal ideal of the local ring $S'_N$, and $e_\psi(u_N)=e_{\psi'}(g)^{p^e}$, where the coefficients of $\psi'$ are those of $\psi$ raised to the power $p^{-e}$. So $e_\psi(u_N)\in K_N^{p^e}$. Lemma~\ref{lem:HSE}, applied in $S'_N$, gives an identity in $K_N^{p^e}[[t^{p^e}]]$. Substituting $t$ for $t^{p^e}$ commutes with $e_\psi$, because its coefficients lie in $\kb=\kb^{p^e}$, and gives \eqref{eq:HSE} for the rescaled structure. We pass to the ultraproduct coefficientwise.
\end{proof}

For $c\in R_\lambda^{I_\lambda}$ the identities of Lemma~\ref{lem:pinu}(b) give
\begin{equation}\label{eq:N}
 e_{\psi_\lambda}(\ell_c(x))=\sum_{i\in I_\lambda}[c_i]\bigl(\pi_i(e_G(x))\bigr),
\end{equation}
where $[c_i]$ is the endomorphism of $\psi_\lambda$ with differential $c_i$. The right side is a polynomial over $\kb$ in $e_G(x)$. The identity holds in every $S_N$, hence in $K^*$.

\begin{lemma}\label{lem:tower}
Let $\sC\subseteq F\subseteq K^*$ be fields and let $M$ be a subfield of $K^*$ containing $\sC$. Then $\trdeg_{\sC}M\geq\trdeg_{\sC}(M\cap F)+\trdeg_F(FM)$.
\end{lemma}

\begin{proof}
Transcendence degree is additive in $\sC\subseteq M\cap F\subseteq M$, and a transcendence basis of $M$ over $M\cap F$ makes $FM$ algebraic over $F$ adjoined that basis.
\end{proof}

\begin{proposition}[multi-scale Schanuel]\label{prop:multiscale}
Let each of $\psi_1,\ldots,\psi_s$ be one of the representatives $\psi_\lambda$, and let $u_j=[u_{j,N}]$ with $u_{j,N}\in\fm_{S_N}$. Suppose that, for each $\lambda$, the $u_j$ attached to $\psi_\lambda$ are honestly linearly independent over $E_\lambda$. Then $\trdeg_{\sC}\sC(u,e_\psi(u))\geq s$.
\end{proposition}

\begin{proof}
We argue by induction on $s$, the case $s=0$ being empty. For each $j$ and $N$ let $e_j(N)$ be the largest $e$ with $u_{j,N}\in K_N^{p^e}$, which is finite for $u_{j,N}\neq0$ by Lemma~\ref{lem:HSformal}(iii). Let $e_N=\min_je_j(N)$, which is finite for $\cU$-almost all $N$, and let $j_0$ attain the minimum for $\cU$-almost all $N$. All $u_j$ lie in $K^*_e$, and $(u,e_\psi(u))$ is an exponential pair in $(K^*_e,D^*_e)$ by Lemma~\ref{lem:ultra}(b). Write $u_{j_0,N}=g_N^{p^{e_N}}$ with $g_N\notin K_N^p$. By Lemma~\ref{lem:HSformal}(ii) some $\delta_{k_0}g_N$ is nonzero, with $k_0$ fixed for $\cU$-almost all $N$. Then $D_e^{*(\varepsilon_{k_0})}(u_{j_0})=[(\delta_{k_0}g_N)^{p^{e_N}}]\neq0$, so the Jacobian rank of $u$ is at least one and $u_{j_0}$ is not constant. Let $F'$ be the constant field of $D^*_e$ and $R'$ the relation system of $u$ modulo $F'$. Theorem~\ref{thm:HSAS} gives $\trdeg_{F'}F'(u,e_\psi(u))\geq1+s-|R'|$, and $|R'|\leq s-1$ because $u_{j_0}\notin F'$.

For $c$ in a basis of $R'$, with entries in the orders $R_\lambda$, let $\kappa_c=\sum_jc_ju_j$. Then $\kappa_c\in F'\cap\sC(u)$ and $e_\psi(\kappa_c)=\sum_j[c_j](e_\psi(u_j))\in\sC(e_\psi(u))$. By Lemma~\ref{lem:ultra}(b) applied to $\kappa_{c,N}\in\fm_{S_N}\cap K_N^{p^{e_N}}$, the pair $(\kappa_c,e_\psi(\kappa_c))$ is exponential, so $e_\psi(\kappa_c)$ is constant. The $\kappa_c$ attached to each class are honestly independent, since $\sum a_c\kappa_c=\kappa_{\sum a_cc}$ and the $u_j$ are honestly independent. By induction $\trdeg_{\sC}\sC(\kappa,e_\psi(\kappa))\geq|R'|$. Lemma~\ref{lem:tower} with $M=\sC(u,e_\psi(u))$ and $F=F'$ gives $\trdeg_{\sC}M\geq|R'|+1+s-|R'|\geq s$.
\end{proof}

\begin{theorem}[Ax-Schanuel in the ultraproduct]\label{thm:ultraAS}
Let $R_\infty$ be the honest relation system of $x^*$, consisting of the $c$ with $\ell_c(x_N)=0$ for $\cU$-almost all $N$. Then
\[
 \trdeg_{\sC}\sC\bigl(x^*,e_G(x^*)\bigr)\geq h+n-|R_\infty| .
\]
\end{theorem}

\begin{proof}
Let $F_1$ be the constant field of $D^*$ and $R_1\supseteq R_\infty$ the relation system of $x^*$ modulo $F_1$. By Lemma~\ref{lem:ultra}(a) and Theorem~\ref{thm:HSAS}, $\trdeg_{F_1}F_1(x^*,e_G(x^*))\geq h+n-|R_1|$. In each class we choose $c$ in a basis of a complement of $R_{\infty,\lambda}$ in $R_{1,\lambda}$, with entries in $R_\lambda$, and put $\kappa_c=\ell_c(x^*)$, an argument for $\psi_\lambda$ with $\kappa_{c,N}\in\fm_{S_N}$. Then $\kappa_c\in F_1\cap\sC(x^*)$, and $e_{\psi_\lambda}(\kappa_c)\in\sC(e_G(x^*))$ by \eqref{eq:N}. It is constant by \eqref{eq:HSE}, because $\kappa_c$ is. These $|R_1|-|R_\infty|$ elements are honestly independent in each class. Proposition~\ref{prop:multiscale} and Lemma~\ref{lem:tower}, with $M=\sC(x^*,e_G(x^*))$ and $F=F_1$, give $\trdeg_{\sC}M\geq(|R_1|-|R_\infty|)+h+n-|R_1|$.
\end{proof}

Lower bounds for transcendence degree pass to ultraproducts by \L{}o\'s's theorem, so \eqref{eq:AS} for each $x_N$ already gives the bound with $|R_\infty|$ replaced by the $\cU$-limit of $|R(x_N)|$. Theorem~\ref{thm:ultraAS} is stronger exactly when the relation systems $R(x_N)$ move along the ultrafilter, and this is the case that matters for the finiteness of the list in Theorem~\ref{thm:UAS}.

\subsection{Proof of Theorem~\ref{thm:UAS}}

The relation systems form a countable set, because each $E_\lambda$ is countable. We enumerate them as $R^{(1)},R^{(2)},\ldots$, with $R^{(1)}$ the full system $R_\lambda=E_\lambda^{I_\lambda}$. Suppose that no finite list works. Then for each $N$ there is a counterexample to the list of the $(R^{(j)})^\perp$ with $j\leq N$. It is given by data $C_N,c_N,a_N,b_N,(S_N,x_N)$ such that $x_N$ satisfies no $R^{(j)}$ with $j\leq N$ and $|R^{(j)}|\geq t_N$, where $t_N=h_N+n-\dim W_{c_N}$. Here $t_N>0$, since otherwise the zero system, which is some $R^{(j)}$, would work for $N\geq j$. Also $h_N\geq1$, since $h_N=0$ forces $x_N=0$, which satisfies $R^{(1)}$ of rank $n\geq t_N$. As $h_N\leq n$ and $t_N\leq2n$, both are constant, equal to $h$ and $t$, on a set in $\cU$. We equip each $K_N$ with the structure of Lemma~\ref{lem:HSformal} and form the ultraproduct.

Fibre dimension is constructible with strata over $\kb$ and invariant under extension of algebraically closed fields \cite[Tags~05F9 and~05F8]{stacks-project}. So each set $\{c:\dim W_c=d\}$ is defined by a quantifier-free formula over $\kb$, and $\dim W_{c^*}=\dim W_{c_N}$ for $c^*=[c_N]$ and $\cU$-almost all $N$. The equations of $W$ vanish at $(a_N+x_N,b_N+e_G(x_N),c_N)$, hence at $(a^*+x^*,b^*+e_G(x^*),c^*)$. Since $a^*,b^*\in\sC$,
\[
 \trdeg_{\sC}\sC(x^*,e_G(x^*))\leq\dim W_{c^*}=h+n-t .
\]
Theorem~\ref{thm:ultraAS} gives $|R_\infty|\geq t$. Now $R_\infty=R^{(j_0)}$ for some $j_0$, and since $R_\infty$ is finite dimensional, $x_N$ satisfies it for $\cU$-almost all $N$. Any such $N\geq j_0$ contradicts the choice of the counterexample. \qed

\begin{remark}\label{rem:genericchar}
Generic characteristic is used in three places. First, an exponential with differential one and coefficients in $\kb$ exists only in generic characteristic, since its coefficients are computed by dividing by $\theta^{q^j}-\theta$. Second, Theorem~\ref{thm:main} measures the defect by $E_\lambda$-linear relations. This encodes that Frobenius is not an endomorphism, and passing to a Frobenius scale maps exponential pairs of $\psi_\lambda$ to exponential pairs of the same module. Third, \eqref{eq:N} and the correspondence between relation systems and special subgroups rest on the separability of morphisms (Lemma~\ref{lem:separable}). For $\mathbb G_m$ in characteristic $p$ the analogue of Theorem~\ref{thm:HSAS} needs Kowalski's correction by the $\mathbb Z_p$-rank \cite{kowalski-2026-green-fields}, and the argument breaks at the first scale, in accordance with the example of Bays and Zilber.
\end{remark}

\section{Weak Zilber-Pink}\label{sec:WZP}

All results of this section are deduced from Theorems~\ref{thm:UAS} and~\ref{thm:UASgeneral}. Apart from these two theorems, the arguments use only Sections~\ref{sec:prelim} to~\ref{sec:AS}.

\subsection{Weak CIT}

Let $V\subseteq G_C$ be irreducible, $J$ a special subgroup, $\gamma\in G(C)$ and $X$ an irreducible component of $V\cap(\gamma+J)$. The \emph{atypicality} of $X$ is $t(X)=\dim X-(\dim V+\dim J-n)$, and $X$ is \emph{atypical} if $t(X)>0$. For a single $X$ the subgroup $J_X$ of Corollary~\ref{cor:closure} has codimension at least $t(X)$, so the content of the following theorem is its uniformity.

\begin{theorem}[weak CIT]\label{thm:weakCIT}
Let $(U_p)_{p\in P}$ be a parametric family of irreducible subvarieties of $G$ over $\kb$. There is a finite set $\cJ$ of proper special subgroups with the following property. Let $C\supseteq\kb$ be algebraically closed, $p\in P(C)$, $J$ a special subgroup, $\gamma\in G(C)$, and let $X$ be an atypical component of $U_p\cap(\gamma+J)$. Then there is $H\in\cJ$ such that the following hold for every $x_0\in X$.
\begin{enumerate}
\item[(a)] $X\subseteq x_0+H$ and $\dim X+\dim H\leq\dim U_p+\dim J$. In particular $\codim H\geq t(X)$.
\item[(b)] Let $J'=(J\cap H)^0$, so that $X\subseteq x_0+J'$. For every irreducible component $V'$ of $U_p\cap(x_0+H)$ containing $X$, $X$ is a component of $V'\cap(x_0+J')$ and $\dim X=\dim V'+\dim J'-\dim H$.
\end{enumerate}
\end{theorem}

Part (b) says that $X$ is typical inside the coset $x_0+H$. It implies (a), since $\dim X+\dim H=\dim V'+\dim J'\leq\dim U_p+\dim J$. Kirby's Theorem~4.6 contains both parts \cite[Theorem~4.6]{kirby-2009-exponential-differential-equations}. For a family of reducible varieties one applies the theorem to the family of irreducible components.

\begin{proof}
For an $E$-rational $L_H$ with $H=H_{L_H}$ let $\cV(L_H)$ be the parametric family of irreducible components of $U_p\cap(x_0+H)$, with parameters $p\in P$ and $x_0\in U_p$. By Theorem~\ref{thm:UASgeneral} applied to the family $S_{L'}\times(V-b')$, with $L'$ in the Grassmannians, $V$ in $\cV(L_H)$ and $b'\in V$, which is constructible by Proposition~\ref{prop:parametric}, there is a finite set $\cL(L_H)$ of $E$-rational subspaces. We build a rooted tree whose root is $\Lie\Gn$ and in which the children of a node $L_H$ are the subspaces $L\cap L_H$ with $L\in\cL(L_H)$ and $\dim(L\cap L_H)<\dim L_H$. Every node has finitely many children and the dimension drops along each edge, so the tree is finite. Let $\cJ$ be the set of the $H_{L_H}$ for the nodes other than the root. It depends only on the family $(U_p)$.

\emph{The descent step.} Let $L_H$ be a node, $H=H_{L_H}$, and suppose that $X\subseteq x_0+H$. Let $J'=(J\cap H)^0$. Then $X\subseteq x_0+J'$, because $X$ is irreducible and contains $x_0$. Let $V'$ be an irreducible component of $U_p\cap(x_0+H)$ containing $X$, a member of $\cV(L_H)$. Since $X\subseteq V'\cap(x_0+J')\subseteq U_p\cap(\gamma+J)$ and $X$ is a component of the right side, $X$ is a component of $V'\cap(x_0+J')$. The coset $x_0+H$ is smooth and irreducible, so every component of $V'\cap(x_0+J')$ has dimension at least $\dim V'+\dim J'-\dim H$. Let $t'=\dim X-(\dim V'+\dim J'-\dim H)\geq0$ and suppose that $t'>0$. Take a smooth point $b'\in X$, let $S=\widehat{\mathcal O}_{X,b'}$, and let $x=\log_G(y)$ for the germ $y$ of $X-b'$. Then $x$ topologically generates $S$, because $y=e_G(x)$ does, so $(S,x)$ is a formal family of dimension $\dim X$. Since $X-b'\subseteq J'$, Lemma~\ref{lem:formal} gives $\nu(x)\in L_{J'}\otimes\Frac S$, so the formal family lies on $S_{L_{J'}}\times(V'-b')$, of dimension $\dim J'+\dim V'$. Theorem~\ref{thm:UASgeneral} gives $L\in\cL(L_H)$ with $\nu(x)\in L\otimes\Frac S$ and $\dim L\leq\dim J'+\dim V'-\dim X=\dim H-t'<\dim H$. By Corollary~\ref{cor:closure}, $X-b'\subseteq H_L$, so $X-b'\subseteq(H_L\cap H)^0=H_{L\cap L_H}$ by Lemma~\ref{lem:structure}(d). Thus $L\cap L_H$ is a child of $L_H$, and $X\subseteq x_0+H_{L\cap L_H}$.

\emph{Conclusion.} We start at the root, where $H=G$, $J'=J$ and $V'=U_p$, so that $t'=t(X)>0$ and the descent step moves to a child. At each node, if some component $V'$ through $X$ has $t'>0$, we apply the descent step again. The dimension drops at each step, so the process stops at a node other than the root at which $t'=0$ for every component $V'$ through $X$. The corresponding $H$ lies in $\cJ$ and satisfies (b), hence (a). The coset $x_0+H$ does not depend on $x_0\in X$.
\end{proof}

By Theorem~\ref{thm:UASgeneral}, Theorem~\ref{thm:weakCIT} also holds for families over any algebraically closed field $K\supseteq\kb$. By Proposition~\ref{prop:allsubgroups} the restriction to special subgroups is necessary.

\subsection{Weakly optimal subvarieties}

For an irreducible $W\subseteq G_C$ the \emph{defect} is $\delta(W)=\dim J_W-\dim W$. Following Habegger and Pila \cite{habegger-pila-2016-atypical} and Daw and Ren \cite{daw-ren-2018-hyperbolic-ax-schanuel}, an irreducible $W\subseteq V$ is \emph{weakly optimal in $V$} if $\delta(W')>\delta(W)$ for every irreducible $W'$ with $W\subsetneq W'\subseteq V$.

\begin{lemma}\label{lem:inherit}
Let $W$ be weakly optimal in $V$. Then $W$ is weakly optimal in every irreducible $V'$ with $W\subseteq V'\subseteq V$, and $W$ is an irreducible component of $V\cap(w+J_W)$ for $w\in W$.
\end{lemma}

\begin{proof}
The first claim is immediate. If $W\subsetneq W'\subseteq V\cap(w+J_W)$ with $W'$ irreducible, then $J_{W'}=J_W$ and $\delta(W')<\delta(W)$, a contradiction.
\end{proof}

\begin{lemma}\label{lem:closuresfinite}
For a parametric family $(V_c)$ of irreducible subvarieties of $G$ over $\kb$, the set of special subgroups $J_{V_c}$, for all algebraically closed $C$ and all $c\in P(C)$, is finite.
\end{lemma}

\begin{proof}
Let $\cL$ be the finite set of Theorem~\ref{thm:UASgeneral} for the family $S_{L'}\times(V_c-b)$, with parameters $L'$, $c$ and $b\in V_c$. Given $c$, take a smooth point $b\in V_c$ and let $x=\log_G$ of the germ of $V_c-b$. By Corollary~\ref{cor:closure}, $L_x=L_J$ with $J=J_{V_c}$, so the formal family lies on $S_{L_J}\times(V_c-b)$, of dimension $\dim J+\dim V_c$. Theorem~\ref{thm:UASgeneral} gives $L\in\cL$ with $L\supseteq L_x=L_J$ and $\dim L\leq\dim J$. Hence $L=L_J\in\cL$.
\end{proof}

\begin{theorem}[finiteness of weakly optimal closures]\label{thm:optimal}
For a parametric family $(V_c)$ of irreducible subvarieties of $G$ over $\kb$ there is a finite set $\Sigma$ of special subgroups such that $J_W\in\Sigma$ for every algebraically closed $C\supseteq\kb$, every $c\in P(C)$ and every $W$ weakly optimal in $V_c$. Equivalently, $\langle W\rangle$ is a translate of a member of $\Sigma$.
\end{theorem}

\begin{proof}
We prove by induction on $d$ the following statement $\mathrm P(d)$. For every special $H$ with $\dim H\leq d$ and every parametric family $\cV=(V_c)$ of irreducible subvarieties, each contained in a coset of $H$, there is a finite set $\Sigma(\cV)$ with $J_W\in\Sigma(\cV)$ for all weakly optimal $W$ in all $V_c$. For $d=0$ every member is a point and $J_W=0$. The theorem is $\mathrm P(n)$ with $H=G$.

Let $W$ be weakly optimal in $V=V_c\subseteq b+H$, let $J=J_W$, which is contained in $H$, and let $w\in W$. By Lemma~\ref{lem:inherit}, $W$ is a component of $V\cap(w+J)$. Let $t_H=\dim W-(\dim V+\dim J-\dim H)$.

If $t_H\leq0$, then $\delta(W)\geq\dim H-\dim V\geq\dim J_V-\dim V=\delta(V)$, since $J_V\subseteq H$. Weak optimality forces $W=V$, and $J_W=J_{V_c}$ lies in the finite set $\Sigma_0$ of Lemma~\ref{lem:closuresfinite}.

If $t_H>0$, we apply Theorem~\ref{thm:UASgeneral} to the family $S_{L'}\times(V_c-w)$, with parameters $L'$, $c$ and $w\in V_c$, and to $x=\log_G$ of the germ of $W-w$ at a smooth point $w$. The formal family lies on $S_{L_J}\times(V_c-w)$, of dimension $\dim J+\dim V$. We get $L\in\cL(\cV)$ with $L\supseteq L_J$ and $\dim L\leq\dim J+\dim V-\dim W=\dim H-t_H<\dim H$. Let $L_1=L\cap L_H$ and $H_1=H_{L_1}$. Then $J\subseteq H_1\subsetneq H$ and $W\subseteq w+H_1$. Let $V_1$ be the component of $V\cap(w+H_1)$ containing $W$. By Lemma~\ref{lem:inherit}, $W$ is weakly optimal in $V_1$. The components of $V_c\cap(w+H_1)$, for $c\in P$ and $w\in V_c$, form after stratification a parametric family $\cV_L$ over $\kb$ inside cosets of $H_1$, and $\dim H_1<\dim H\leq d$. By $\mathrm P(d-1)$, $J_W\in\Sigma(\cV_L)$. So
\[
 \Sigma(\cV)=\Sigma_0\cup\bigcup_{L\in\cL(\cV),\ L\not\supseteq L_H}\Sigma(\cV_L)
\]
is finite.
\end{proof}

Daw and Ren obtain the same finiteness from a non-uniform Ax-Schanuel theorem and o-minimal definability \cite[Proposition~6.3]{daw-ren-2018-hyperbolic-ax-schanuel}. Here Theorem~\ref{thm:UAS} replaces definability. Theorem~\ref{thm:optimal} also gives the codimension part of Theorem~\ref{thm:weakCIT}. If $X$ is an atypical component of $V\cap(\gamma+J)$, then $\delta(X)\leq n-\dim V-t(X)$. An irreducible $Y$ of maximal dimension among those with $X\subseteq Y\subseteq V$ and $\delta(Y)\leq\delta(X)$ is weakly optimal, and $\codim J_Y=n-\dim Y-\delta(Y)\geq t(X)$.

\subsection{The anomalous locus}

An irreducible $X\subseteq V$ of positive dimension is \emph{anomalous} in $V$ if $X\subseteq b+J$ for a special $J$ with $\dim X>\max(0,\dim V+\dim J-n)$. This is the notion of Bombieri, Masser and Zannier for tori \cite{bombieri-masser-zannier-2007-anomalous}.

\begin{corollary}\label{cor:anomalous}
Let $V\subseteq G_C$ be irreducible. The union $V^{\mathrm{an}}$ of the anomalous subvarieties of $V$ is Zariski closed. Explicitly, with $\Sigma$ given by Theorem~\ref{thm:optimal} for the single variety $V$,
\[
 V^{\mathrm{an}}=\bigcup_{H\in\Sigma}\bigl\{v\in V:\dim_v\bigl(V\cap(v+H)\bigr)>\max(0,\dim V+\dim H-n)\bigr\}.
\]
\end{corollary}

\begin{proof}
Every point of the right side lies on an anomalous subvariety, and each set on the right is closed by upper semicontinuity of the local fibre dimension of $V\to G/H$. Conversely let $X$ be anomalous. Among the irreducible $W$ with $X\subseteq W\subseteq V$ we choose one with $\delta(W)$ minimal, and of maximal dimension among those. Then $W$ is weakly optimal and $\delta(W)\leq\delta(X)\leq\dim J-\dim X<n-\dim V$. So $\dim W>\dim V+\dim J_W-n$, $\dim W\geq1$ and $J_W\in\Sigma$, and every point of $X$ lies in the set indexed by $J_W$.
\end{proof}

This is the analogue of the structure theorem for anomalous subvarieties of tori \cite[Theorem~1.4]{bombieri-masser-zannier-2007-anomalous}, as stated in \cite[Theorem~1.1(a)]{ghioca-nguyen-2016-dynamical-anomalous}.

\section{Examples and counterexamples}\label{sec:examples}

\subsection{Frobenius and special subgroups}

\begin{proposition}\label{prop:sepisog}
Let $\alpha:G\to G$ be an isogeny of algebraic groups whose graph $\Gamma_\alpha$ is a special subgroup of $G\times G$. Then $\alpha$ is separable. In particular no $\alpha=\beta\circ\Fr_{p^e}$ with $e\geq1$ has special graph.
\end{proposition}

\begin{proof}
The normalization of $G\times G$ may be taken to be $\Gn\times\Gn$ with $\pi\times\pi$ and $\nu\times\nu$. Write $\Gamma_\alpha=H_L$ with $\dim L=n$. For the generic formal point $y$ of $\widehat G_0$ the point $(\nu\log_Gy,\nu\log_G\alpha(y))$ lies on $L$ by Lemma~\ref{lem:formal}. The coordinates of each component are algebraically independent over $C$, because $\alpha$ is finite and dominant, so each projection $L\to C^n$ is surjective, hence an isomorphism. Thus $L$ is the graph of an invertible matrix, block diagonal over the classes. Let $B'=H'_L\subseteq\Gn\times\Gn$, a connected group with Lie algebra $L$, so both projections $B'\to\Gn$ are \'etale isogenies. Let $F$ be the image under the second projection of the kernel of the first, a finite \'etale subgroup, and let $\rho:\Gn\to\Gn/F$ be the quotient map, which is separable. Then $\beta=\rho\circ\mathrm{pr}_2\circ\mathrm{pr}_1^{-1}$ is a well defined homomorphism with invertible differential, hence a separable isogeny, and $\rho\circ\pi\circ\alpha=\beta\circ\pi$ because $(\pi y,\pi\alpha y)\in B'$. Inseparable degrees multiply, so the inseparable degree of $\alpha$ is $1$.
\end{proof}

Separable special isogenies need not be morphisms of $A$-modules. In Example~\ref{ex:BNS} the automorphism $(u,v)\mapsto(u,v+u^q)$ has special graph and order $p$.

\begin{proposition}\label{prop:frobgraph}
Let $i\neq j$, $e\geq0$, $c\in C^\times$ and $\Gamma=\{y\in\phi_i\times\phi_j:y_j=cy_i^{p^e}\}$. If $\Gamma$ is special in $\phi_i\times\phi_j$, then $p^em_j=m_i$. Hence for each ordered pair of factors at most one Frobenius exponent occurs in special Frobenius graphs, and none with $e\geq1$ when $m_i=m_j$.
\end{proposition}

\begin{proof}
$\Gamma=H_L$ with $\dim L=1$. Since $\Gamma$ projects onto both factors, $i$ and $j$ lie in one class and $L=\{u_j=au_i\}$ with $a\neq0$. Parametrize the germ by $y_i=s$ and $y_j=cs^{p^e}$. Since $\log_\phi(Z)=Z+(\text{terms in }Z^{q^k},k\geq1)$, the lowest terms of the two coordinates of $\nu(\log_Gy)$ are $\beta_is^{m_i}$ and $\beta_jc^{m_j}s^{p^em_j}$. The relation $u_j=au_i$ forces $p^em_j=m_i$.
\end{proof}

In Example~\ref{ex:BNS} we have $(m_i,m_j)=(q,1)$, and the special graph $v=u^q$ has $p^e=q$. Frobenius twists between factors cannot be iterated, because going from factor $i$ to factor $j$ and back would need $p^{e+e'}m_i=m_i$. So all Frobenius twists in special subgroups pass through the fixed isogeny $\pi$, with exponents determined by $G$.

\subsection{All algebraic subgroups are too many}

\begin{proposition}\label{prop:allsubgroups}
Let $G=C^4$ be the fourth power of the Carlitz module, let $X=\{v=u^{q+1}\}\subseteq\Ga^2$ and $U=X\times X\subseteq\Ga^4$. For $j\geq1$ let $H_j=\{(u,v,u',v'):u'=u^{q^j},\ v'=v^{q^j}\}$. Then $U\cap H_j$ is an atypical curve of atypicality $1$ for every $j$, and there is no finite set of proper algebraic subgroups of $\Ga^4$ such that each $U\cap H_j$ lies in a coset of one of them. The subgroups $H_j$ are not special.
\end{proposition}

\begin{proof}
$U\cap H_j=\{(s,s^{q+1},s^{q^j},s^{(q+1)q^j})\}$ is a curve, where dimension $0$ is expected. Every proper algebraic subgroup of $\Ga^2$ lies in the kernel of a nonzero additive polynomial $F_1(u)+F_2(v)$, and $F_1(s)+F_2(s^{q+1})\neq0$, because $q+1$ is prime to $p$ and so the monomials $s^{p^k}$ and $s^{(q+1)p^{k'}}$ never coincide. So $X$ lies in no coset of a proper algebraic subgroup. Since $z\mapsto(z,z^{(q^j)})$ is an isomorphism $\Ga^2\to H_j$, where $z^{(q^j)}$ denotes the coordinatewise power, the curve $(U\cap H_j)-x_0$ generates $H_j$. For $j\neq j'$ the equations $z^{q^j}-z^{q^{j'}}=c$ have finitely many solutions, so $H_j+H_{j'}=\Ga^4$, and a proper subgroup contains at most one $H_j$. Finally all $m_i=1$ here, so the special subgroups are the sub-$\Phi$-modules by Proposition~\ref{prop:submodules}(c), and $H_j$ is not $\Phi_T$-stable, because $C_T(u)^{q^j}\neq C_T(u^{q^j})$.
\end{proof}

This is the mechanism of Bays and Zilber transported to $\Ga$, and Proposition~\ref{prop:sepisog} explains why special subgroups exclude it. In special characteristic the same mechanism destroys weak CIT even for sub-modules.

\subsection{Special characteristic}

\begin{proposition}\label{prop:specialchar}
Let $K$ be an algebraically closed field of characteristic $p$, let $\psi$ be the Drinfeld module of special characteristic with $\psi_T(Z)=Z^q$, and let $G=\psi^4$, with special subgroups the connected sub-$A$-modules. Let $V=\{xy=1\}\subset\Ga^2$ and $U=V\times V$. There is no finite set $\cJ$ of proper connected sub-modules with the property of Theorem~\ref{thm:weakCIT}(a) for the surface $U$.
\end{proposition}

\begin{proof}
For $j\geq1$ let $H_j=\{y_3=y_1^{q^j},\ y_4=y_2^{q^j}\}$, the graph of $\psi_{T^j}$ on $\psi^2$. It is a connected sub-module of dimension $2$. Since $V$ is defined over $\Fq$, $\psi_{T^j}(V)=V$, and $U\cap H_j=X_j=\{(x,x^{-1},x^{q^j},x^{-q^j})\}$ is an irreducible curve with $t(X_j)=1$. Suppose that $\cJ$ exists. Then one $J\in\cJ$ satisfies $X_j\subseteq s_j+J$ for infinitely many $j$. For such $j$ and $x_0\in X_j$, $J$ contains the algebraic subgroup generated by $X_j-x_0$. This subgroup lies in $H_j$ and projects onto the subgroup of $\Ga^2$ generated by $V-v_0$, which is $\Ga^2$, because $V$ is not a coset of a one-dimensional subgroup. Indeed $V+(a,b)=V$ would give $bx^2+abx+a=0$ identically. So the subgroup is all of $H_j$, and $J\supseteq H_j+H_{j'}$ for some $j\neq j'$. But $H_j\cap H_{j'}$ is finite, so $H_j+H_{j'}=G$, which contradicts properness.
\end{proof}

This is the example of Bays and Zilber and Proposition~\ref{prop:allsubgroups} transported to a module in which Frobenius is an endomorphism. It shows that generic characteristic is a necessary hypothesis of Theorem~\ref{thm:weakCIT}.

\begin{proposition}\label{prop:baker}
In each of the examples of Baker in special characteristic \cite[Propositions~5.2 and~5.3 and Theorem~5.4]{baker-2026-unlikely-intersections-drinfeld}, every listed maximal atypical subvariety is a translate of one fixed proper coordinate sub-module whose codimension is at least its atypicality. So the listed families are counterexamples to the full Zilber-Pink conjecture but do not contradict weak CIT.
\end{proposition}

\begin{proof}
For $\psi_T(Z)=Z^q$ Baker considers the points $(c,c^{-1})$ of the hyperbola in $\psi^2$, for which $J=\{0\}$ works, and the curves $\{c\}\times\{c^{-1}\}\times\Ga$ in $\psi^3$, which are translates of $0\times0\times\psi$ of codimension $2$. He also considers the subvarieties $\{c\}\times\{c^{-1}\}\times G'$, translates of $0\times0\times G'$ of codimension $2$ and atypicality $1$, and the curves $\{(c,c^{-1},c^a,tc^b,w)\}$, translates of $0^4\times\psi$ of codimension $4$ and atypicality $1$.
\end{proof}

In these examples the torsion of $\psi$ is $\bar\F_q$, so torsion translates are abundant. This matters for the arithmetic conjecture, in which only torsion translates are special, and not for weak CIT, in which all translates are allowed.

\subsection{Invariant curves}

\begin{proposition}\label{prop:necessary}
Let $G'=\phi_1\times\phi_2$, let $a\in A\setminus\Fq$ and let $V\subset G'_K$ be an irreducible curve with $\Phi_a(V)\subseteq V$. If the conclusion of Theorem~\ref{thm:weakCIT}(a) holds for $G'\times G'$ and the surface $V\times V$, then $V$ is a coset of a special subgroup.
\end{proposition}

\begin{proof}
Let $H_j$ be the graph of $\Phi_{a^j}$, a sub-module of $G'\times G'$ and hence special by Proposition~\ref{prop:submodules}(a). Since $\Phi_{a^j}$ is finite, $\Phi_{a^j}(V)=V$, so $(V\times V)\cap H_j=X_j$ is the graph of $\Phi_{a^j}$ on $V$, a curve with $t(X_j)=1$. If $V$ is a coset $v_0+H'$ of a one-dimensional subgroup, then $\Phi_a(H')\subseteq H'$, and $H'$ is special by Proposition~\ref{prop:submodules}(a). Otherwise $V-v_0$ generates $G'$, so the subgroup generated by $X_j-x_0$ is $H_j$, and $H_j\cap H_{j'}\cong\ker\Phi_{a^j-a^{j'}}$ is finite for $j\neq j'$. As in the proof of Proposition~\ref{prop:specialchar}, no finite list of proper subgroups explains all $X_j$.
\end{proof}

Theorem~\ref{thm:weakCIT} therefore implies that invariant curves in $G'$ are weakly special. The following theorem proves this directly, with a sharper conclusion. It uses neither Ax-Schanuel nor the classification of invariant varieties of Medvedev and Scanlon \cite{medvedev-scanlon-2014-invariant-varieties}, which rests on Ritt's theory of polynomial decompositions in characteristic zero. It uses two features of Drinfeld modules of generic characteristic. The map $\Phi_a$ is \'etale, and its multiplier $a(\theta)$ at $0$ is not a root of unity.

\begin{theorem}\label{thm:invariant}
Let $K\supseteq\kb$ be algebraically closed, $a\in A\setminus\Fq$, and let $V\subset G_K$ be an irreducible curve with $\Phi_a(V)\subseteq V$. Then $V=x_0+B$, where $x_0\in G(\kb)$ satisfies $\Phi_a(x_0)=x_0$ and $B$ is a one-dimensional sub-$\Phi$-module. In particular $V$ is a torsion translate of a special subgroup and is defined over $\kb$. The factors $\phi_i$ for which the coordinate $y_i$ is not constant on $V$ are pairwise isogenous. Conversely, if $B$ is a one-dimensional sub-$\Phi$-module and $\Phi_a(x_0)-x_0\in B$, then $\Phi_a(x_0+B)=x_0+B$.
\end{theorem}

\begin{proof}
Let $\alpha=a(\theta)$.

\emph{Step 1: separability and degree.} Each $\phi_{i,a}$ is an additive polynomial of degree $q^{r_i\deg a}$ with linear coefficient $\alpha\neq0$, so $\Phi_a$ is finite and \'etale. Hence $\Phi_a(V)=V$ and $f=\Phi_a|_V$ is finite and surjective. The scheme $\Phi_a^{-1}(V)$ is \'etale over $V$, hence reduced, and $V$ is one of its components. So $K(V)$, viewed over $K(V)$ through $f^*$, is a factor of the finite \'etale algebra given by the generic fibre, and $f$ is separable. If $y_i|_V$ is not constant, comparing degrees in $y_i\circ f=\phi_{i,a}\circ y_i$ gives $\deg f=q^{r_i\deg a}$. So these $r_i$ coincide, $D=\deg f$ is a power of $p$, and $D\geq2$. A coordinate that is constant on $V$, with value $c_i$, satisfies $\phi_{i,a}(c_i)=c_i$.

\emph{Step 2: a fixed point.} Let $\tilde V$ be the normalization of $V$, $Y$ its smooth projective model and $\Sigma=Y\setminus\tilde V$, which is finite and nonempty. Since $f^*$ preserves integral closures, $f$ lifts to a finite map $\tilde f:\tilde V\to\tilde V$ and extends to $\bar f:Y\to Y$ of degree $D$, separable by Step 1. The preimage $\bar f^{-1}(\tilde V)$ is an irreducible open subset of $Y$ in which $\tilde V$ is open and, because $\tilde f$ is proper, closed. So $\bar f^{-1}(\tilde V)=\tilde V$ and $\bar f^{-1}(\Sigma)=\Sigma$. Since $\bar f$ is surjective, it permutes $\Sigma$, and each point of $\Sigma$ has ramification index $D$. Hurwitz's formula $2g-2=D(2g-2)+\deg R$ holds for separable maps in every characteristic, and a point of ramification index $e$ divisible by $p$ contributes at least $e$ to $\deg R$ \cite[Chapter~IV, Proposition~2.2]{hartshorne-1977-algebraic-geometry}. So $\deg R\geq|\Sigma|D$. If $g\geq1$ the right side exceeds $2g-2$. Hence $g=0$ and $2D-2\geq|\Sigma|D$, which forces $|\Sigma|=1$. So $\tilde V\cong\A^1$, $\tilde f$ is a polynomial of degree $D\geq2$, and it has a fixed point, whose image $x_0\in V$ satisfies $\Phi_a(x_0)=x_0$. Then $x_0$ lies in the finite group $\ker\Phi_{a-1}\subseteq G(\kb)$, and $V_0=V-x_0$ satisfies $\Phi_a(V_0)=V_0$ and $0\in V_0$.

\emph{Step 3: linearization.} Let $\mathcal R=K[[y_1,\ldots,y_n]]$ and let $I$ be the ideal of $V_0$ in $\mathcal R$. Composition with $\Phi_a$ is an automorphism $\sigma$ of $\mathcal R$ with $\sigma(I)\subseteq I$, hence $\sigma(I)=I$ by Noetherianity, and some power $\sigma^N$ fixes each minimal prime of $I$. Let $\fp$ be one of them. Then $\dim\mathcal R/\fp=1$. Indeed $\dim\mathcal R/\fp\leq\dim\mathcal R/I=1$, and if it were $0$, then $\fp$ would be the only prime containing $I$ and $\dim\mathcal R/I$ would be $0$. In the coordinates $u_i=\log_{\phi_i}(y_i)$ we have $\mathcal R=K[[u]]$, and $\sigma^N$ is the scaling $F(u)\mapsto F(\alpha^Nu)$, with the same scalar on every coordinate. Let $F=\sum_jF_j\in\fp$ with $F_j$ homogeneous of degree $j$. The scaling acts diagonalizably on $\mathcal R/\fm^{M'}$ with the pairwise distinct eigenvalues $\alpha^{Nj}$, $j<M'$, so $F_j\in\fp+\fm^{M'}$ for all $M'$, and $F_j\in\fp$ by Krull's intersection theorem. So $\fp$ is generated by a homogeneous prime of $K[u]$ of dimension one, which is the ideal of a line $Kw$. Thus the branch is the formal curve $\Gamma=\{e_G(sw)\}$, a formal subgroup with $\Phi_b(\Gamma)=\Gamma$ for every $b\in A$.

\emph{Step 4: a sub-module.} Let $Z$ be an irreducible variety, $z\in Z$, and let $h$ be a regular function on $Z$ that vanishes on one formal branch of $Z$ at $z$. Then $h=0$, because the branch is a minimal prime of the completed local ring, which contracts to the zero ideal of the local domain by flatness and going down. We apply this to $Z=V_0\times V_0$ at $(0,0)$ and the branch $\Gamma\times\Gamma$. The functions $g(y+y')$ with $g$ in the ideal of $V_0$ vanish on it, because $\Gamma+\Gamma\subseteq\Gamma$. So $V_0+V_0\subseteq V_0$. In the same way $-V_0\subseteq V_0$ and $\Phi_b(V_0)\subseteq V_0$ for all $b\in A$. So $B=V_0$ is a one-dimensional sub-$\Phi$-module, special by Proposition~\ref{prop:submodules}(a).

\emph{Step 5: the remaining assertions.} Let $\Ga\to B$ be an isomorphism, $s\mapsto(P_1(s),\ldots,P_n(s))$, with additive $P_i$, some $P_i\neq0$. The induced action makes $\Ga$ a module $\psi$ with differential $\theta$, because an isomorphism of smooth groups is an isomorphism on Lie algebras. From $\phi_{i,T}\circ P_i=P_i\circ\psi_T$ with $P_i\neq0$ we get $\deg\psi_T=q^{r_i}>1$, so $\psi$ is a Drinfeld module of generic characteristic, and the nonzero $P_i$ are isogenies. So the corresponding factors are isogenous. The group $B$ contains infinitely many torsion points, which lie in $G(\kb)$ because each $\phi_{i,b}$ is separable with coefficients in $\kb$. An infinite subset of an irreducible curve is dense, so $B$ is defined over $\kb$, and so is $V$. For the converse, $\Phi_a|_B$ is a nonzero endomorphism of a Drinfeld module and hence surjective, so $\Phi_a(x_0+B)=x_0+B$. Since $\Phi_{a-1}|_B$ is also surjective, the coset contains a fixed point of $\Phi_a$.
\end{proof}

\begin{corollary}\label{cor:invariantplane}
For $G'=\phi_1\times\phi_2$ and $a\in A\setminus\Fq$, the irreducible curves $V$ with $\Phi_a(V)\subseteq V$ are the lines $\{c\}\times\Ga$ with $\phi_{1,a}(c)=c$ and $\Ga\times\{c\}$ with $\phi_{2,a}(c)=c$, and, only if $\phi_1$ and $\phi_2$ are isogenous, the curves $x_0+\{(P(s),Q(s))\}$ with $\Phi_a(x_0)=x_0$, where $P:\psi\to\phi_1$ and $Q:\psi\to\phi_2$ are nonzero morphisms from a Drinfeld module $\psi$. All of them are torsion translates of special subgroups, in accordance with Proposition~\ref{prop:necessary} and Theorem~\ref{thm:weakCIT}.
\end{corollary}

\begin{proof}
This follows from Theorem~\ref{thm:invariant} and Step 5 of its proof.
\end{proof}

The special graph $v=u^q$ of Example~\ref{ex:BNS} is never $\Phi_a$-invariant, as Theorem~\ref{thm:invariant} requires. Invariance of $y_2=cy_1^{q^e}$ with $e\geq1$ would give $\alpha c=c\alpha^{q^e}$. For $\psi_T(Z)=Z^q$ both features used in the proof fail, and the hyperbola $xy=1$ is invariant without being a coset.

For subvarieties of higher dimension the linearization of Step 3 still works at a periodic point.

\begin{theorem}\label{thm:periodic}
Let $V\subseteq G_K$ be irreducible with $\Phi_a(V)\subseteq V$ for some $a\in A\setminus\Fq$, and suppose that $V$ contains a periodic point $x_0$ of $\Phi_a$. Then $V=x_0+B$ for a sub-$\Phi$-module $B$. In particular $V$ is a torsion translate of a special subgroup.
\end{theorem}

\begin{proof}
Let $\Phi_{a^k}(x_0)=x_0$. Then $V_0=V-x_0$ satisfies $\Phi_{a^k}(V_0)=V_0$ by Step 1 of the previous proof, which works in every dimension. The local ring of $V_0$ at $0$ is an excellent local domain, so its completion is equidimensional \cite[(7.8.3)]{grothendieck-1965-ega-iv-2}, and every formal branch at $0$ has dimension $h=\dim V$. As in Step 3, a branch $\fp$ fixed by a power of $\sigma$ is generated by a homogeneous prime of dimension $h$, the ideal of an irreducible cone $\mathcal C\subseteq\A^n$. The formal family $S=\mathcal R/\fp$ with $x=u$ modulo $\fp$ has dimension $h$, and $(x,e_G(x))$ lies on $\mathcal C\times V_0$, of dimension $2h$. Theorem~\ref{thm:formalAS} gives $\dim L_x\leq h$. By Lemma~\ref{lem:formal} the branch lies on $H_{L_x}$, so $\dim L_x=h$, and by the fact in Step 4, $V_0\subseteq H_{L_x}$. Equal dimensions give $V_0=H_{L_x}$. The cone $\mathcal C$ is stable under the scalings by $b(\theta)$, so $\Phi_b$ maps the branch into itself for every $b\in A$, and Step 4 gives $\Phi_b(V_0)\subseteq V_0$.
\end{proof}

\subsection{Constants}

Kowalski notes that every point over $\bar\F_p$ of the curve $x_1+x_2=1$ in $\mathbb G_m^2$ satisfies two independent multiplicative relations \cite[Section~6.3.1]{kowalski-2026-green-fields}. This concerns arithmetic statements about points over $\bar\F_p$. The additive analogue $y_1+y_2=1$ in $\phi^2$ is a coset of the sub-module $y_1=-y_2$, so it is weakly special and plays no role.

\section{Further directions}\label{sec:further}

\paragraph{The full conjecture.} Theorem~B bounds the special subgroups that account for atypical intersections, but it allows arbitrary translates. In the analogue of the Zilber-Pink conjecture only torsion translates of special subgroups are special, and the conjecture predicts that a subvariety of $G$ contains only finitely many maximal atypical subvarieties. In characteristic zero, the passage from weak statements to the full conjecture combines o-minimal counting with lower bounds for Galois orbits \cite{habegger-pila-2016-atypical}. For products of two Drinfeld modules of equal rank, Binyamini, Novikov and Saettone carried out the counting step with a rigid analytic counting theorem \cite{bns-2026-pila-zannier-drinfeld}. It would be interesting to combine Theorem~B with such counting results and with arithmetic bounds to approach the full conjecture for products of Drinfeld modules of arbitrary ranks.

\paragraph{Special characteristic and $t$-modules.} Proposition~\ref{prop:specialchar} shows that Theorem~B fails in special characteristic, where the sub-modules $H_j$, the graphs of the powers of Frobenius, give infinitely many atypical intersections. It would be interesting to find a form of Theorem~B in special characteristic in which such sub-modules are grouped into finitely many families. Finally, the proof rests on the Ax-Schanuel theorem for products of Drinfeld modules \cite{todorov-2026-unified-schanuel}, and it is natural to ask for extensions of both to Anderson $t$-modules, for which the Manin-Mumford problem was studied by Demangos \cite{demangos-2016-manin-mumford-t-modules}.

\section{Formal verification}\label{sec:formal}

Theorems~A to~E and the other results listed in Table~\ref{tab:lean} have been formalized in the Lean~4 proof assistant \cite{demoura2021lean4}, using the Mathlib library \cite{mathlib2020}. The Lean source is available on \href{https://github.com/atodorov284/drinfeld-weak-zilber-pink}{GitHub} \cite{drinfeldweakzilberpink}. It has been independently verified and registered in the Palomar registry of machine-checked Lean formalizations as entry \texttt{PALOMAR-2026-12-25-000061}, version~1 \cite{palomar2026weakzilberpink}. It is written for Lean version 4.36.0, Mathlib commit \texttt{fc4f59e} and version 4.36.0 of the Tau Ceti library, and it consists of about 260 files. It contains no unproved statements, and every theorem depends only on the three standard axioms of Lean, namely propositional extensionality, the axiom of choice and the soundness of quotients. Theorem~\ref{thm:main} is formalized in \cite{unifieddrinfeldschanuel}, and the part of that formalization used here is included in the repository. As there, Pink's open image theorem and the Tate conjecture for Drinfeld modules are not formalized. They are stated as propositions and appear as hypotheses of the formal versions of the results whose proofs use Theorem~\ref{thm:main}. Theorems~D and~E and the results of Section~\ref{sec:special} do not depend on them.

\subsection{The formal statements}

In the formalization, $\Fq$ is an arbitrary finite field, $k$ is the field of rational functions over it, and $\kb$ is any algebraically closed algebraic extension of $k$. The fields $C$ range over the algebraically closed fields containing $\kb$ in one universe, in which the two hypotheses are also quantified. Varieties are represented by their sets of $C$-points, cut out by ideals of polynomials, and parameter varieties are closed subsets of affine space. A formal family is a quotient $S=C[[X_1,\ldots,X_n]]/\fp$ by a prime ideal with $x_i=X_i\bmod\fp$, which is no loss of generality because the $x_i$ topologically generate $S$. Lower bounds for transcendence degrees are stated in the following equivalent form. For every integer $h$ at most the Krull dimension of $S$, there are $h+\dim L_x$ elements among the $x_i$ and the coordinates of $e_G(x)$ that are algebraically independent over $C$. An $E$-rational subspace $L$ is encoded by the linear relations over the fields $E_\lambda$ that cut it out. Since the homomorphism $\pi$ is not formalized, the special subgroup $H_L$ is defined through the criterion of Lemma~\ref{lem:formal}, as the set of $C$-points at which every polynomial $f$ vanishes such that $f(e_G(x))=0$ for all formal families $(S,x)$ over $C$ with $\nu(x)\in L\otimes\Frac S$. The formal versions of Lemma~\ref{lem:structure}(b) show that this is a connected algebraic subgroup of dimension $\dim L$ and that it equals $e_G(S_L)$ over $\Cinf$, which identifies it with Definition~\ref{def:special}. The analytic statements hold for every complete, algebraically closed, ultrametric field over $k$ in which $|\theta|=q$ and every nonzero constant has absolute value one, among them $\Cinf$. In them the polydisc is centred at $0$ and the analytic subvariety is the zero set of a prime ideal of the affinoid algebra. Corollary~\ref{cor:anomalous} asserts that the anomalous locus is the union of the sets in its statement over some finite set of special subgroups, and Theorem~E is stated over a single algebraically closed field, which is stronger than the failure of the property for all fields at once. In Theorem~\ref{thm:invariant} the formal statement gives the point $x_0$ over $\kb$ but not the assertion that $V$ is defined over $\kb$, and only the formal part of Proposition~\ref{prop:intrinsic} is formalized.

\subsection{Checking the statements}

A formal proof is only as reliable as the formal statement it proves. To make the statements easy to check, the repository contains a file \texttt{Challenge.lean} that states the principal results using only Mathlib, together with every definition they use, while their proofs are omitted. These are Theorems~B to~E, Theorem~\ref{thm:UAS}, Theorem~\ref{thm:analyticAS}, the formal part of Proposition~\ref{prop:intrinsic}, Lemma~\ref{lem:structure}(b), Corollaries~\ref{cor:closure} and~\ref{cor:anomalous}, and statements showing that the hypotheses other than the two Galois-theoretic ones can be satisfied. The tool \texttt{lake comparator} checks that the formal development proves exactly these statements, with the same definitions. The remaining results of Table~\ref{tab:lean} are formalized in the same development, with statements that use the same definitions.

\subsection{Correspondence with the paper}

The formal proofs follow the arguments of the paper. Table~\ref{tab:lean} lists the formal statements, whose names are in the namespace \texttt{DrinfeldWeakZilberPink}.

\begin{table}[!ht]
    \centering
    \caption{Formal statements of the results.}\label{tab:lean}
    \vspace{0.5em}
    \renewcommand{\arraystretch}{1.25}
    \small
    \begin{tabular}{@{}l@{\hspace{2em}}l@{}}
        \toprule
        Result & Lean declarations\\
        \midrule
        Lemma~\ref{lem:structure} & \texttt{lieSet\_isConnAlgSubgroup}, \texttt{special\_isConnAlgSubgroup},\\
        & \texttt{specialSet\_subset\_iff}, \texttt{specialSet\_inter\_add},\\
        & \texttt{special\_exp\_image}, \texttt{exp\_preimage\_special}\\
        Lemma~\ref{lem:formal} & \texttt{formal\_criterion}\\
        Corollary~\ref{cor:closure} & \texttt{special\_closure}, \texttt{weaklySpecial\_closure}\\
        Theorem~\ref{thm:formalAS} & \texttt{formalAS}, \texttt{formalAS\_variety}\\
        Theorem~\ref{thm:analyticAS} & \texttt{analyticAS}\\
        Theorem~\ref{thm:AL} & \texttt{AL}, \texttt{AL\_maximal}\\
        Proposition~\ref{prop:intrinsic}, formal part & \texttt{intrinsic}\\
        Proposition~\ref{prop:submodules} & \texttt{submodule\_special}, \texttt{submodule\_iff\_blocks},\\
        & \texttt{special\_eq\_submodule\_iff}\\
        Theorems~\ref{thm:UAS} and~\ref{thm:UASgeneral} & \texttt{UAS}, \texttt{UASgeneral}\\
        Lemmas~\ref{lem:HSE} and~\ref{lem:HSformal} & \texttt{HSE}, \texttt{HSformal}, \texttt{HSformal\_frob}\\
        Theorem~\ref{thm:HSAS} & \texttt{HSAS}\\
        Proposition~\ref{prop:multiscale} & \texttt{multiscale}\\
        Theorem~\ref{thm:ultraAS} & \texttt{ultraAS}\\
        Theorem~\ref{thm:weakCIT} & \texttt{weakCIT}\\
        Theorem~\ref{thm:optimal} & \texttt{optimal}\\
        Corollary~\ref{cor:anomalous} & \texttt{anomalous}\\
        Proposition~\ref{prop:specialchar} & \texttt{specialchar\_counterexample}\\
        Theorem~\ref{thm:invariant} & \texttt{invariant}, \texttt{invariant\_isogenous}, \texttt{invariant\_converse}\\
        Theorem~\ref{thm:periodic} & \texttt{periodic}\\
        \bottomrule
    \end{tabular}
\end{table}

\section*{Declarations}
Generative AI tools were used throughout the development of this work. The mathematical arguments were developed by the author with the assistance of Claude Opus 5.5, and the formalization in Lean~4 was carried out by AI agents using Claude Opus 5.5.

The mathematical arguments and the correspondence between the statements in the manuscript in natural language and their formal Lean counterparts were assessed on multiple occasions using Claude Opus 5.5. The formal proofs were checked by the Lean kernel, and the formalization was subsequently verified and registered in the Palomar registry.

The manuscript was prepared by the author with the assistance of Claude Opus 5.5.

\newcommand{\doi}[1]{doi:~\href{https://doi.org/#1}{\nolinkurl{#1}}}
\bibliographystyle{plainnat}
\bibliography{refs}

\end{document}